\documentclass[12pt,a4paper,oneside]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,textwidth=135mm,textheight=202mm,centering,headheight=17pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,mathrsfs}
\usepackage{microtype,fancyhdr,xcolor,tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage[unicode]{hyperref}
\definecolor{ink}{RGB}{30,49,75}
\definecolor{vir}{RGB}{0,96,90}
\definecolor{ochre}{RGB}{162,66,29}
\hypersetup{pdftitle={Admissible mixtures in the weighted Penrose inequality},pdfauthor={David Ganz},pdfsubject={Conformal geometry and semiconvexity},pdfcreator={LaTeX},colorlinks=true,linkcolor=ink,citecolor=vir,urlcolor=vir}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\R}{\mathbb R}

\newcommand{\Sphere}{\mathbb S}
\newcommand{\HH}{\mathcal H}
\newcommand{\PP}{\mathcal P}

\newcommand{\HHull}{\mathcal H_n}

\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\spt}{\operatorname{spt}}
\newcommand{\Div}{\operatorname{div}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\cconv}{\overline{\operatorname{conv}}}
\newcommand{\aff}{\operatorname{aff}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\mADM}{m_{\mathrm{ADM}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doiurl}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries\color{ink}Admissible mixtures in the weighted\\[4pt] Penrose inequality\par}
\vspace{7pt}
{\large David Ganz\par}
\end{center}

\begin{abstract}
We ask which mixtures of positive densities satisfy the curvature
hypothesis in the weighted Riemannian Penrose inequality. We prescribe
the mass and horizon area of every mixture on a Schwarzschild exterior
of dimension $3\le n\le7$. Every mixture has minimal, outer minimizing
boundary. With the scale free to choose and the mass above the bound,
the possible loci in a $d$-simplex are all closed sets for $d\le n$ and
exactly the closed $(d-n)$-semiconvex sets for $d>n$. At equality
the same classification holds if enclosing hypersurfaces can tie in
area. Strict outer minimization reduces the answer to affine sections.

We also classify the loci at fixed Schwarzschild scale, realize closed
families of loci by smoothly varying densities and treat probability
mixtures on a compact manifold. The proof combines a condition on
affine slices with a local construction using first and second
derivatives. A variation of the Newton potential gives rigidity under
strict minimization without an equality theorem for a specified
horizon. In the unrestricted realization regimes, testing all mixtures
supported on at most $n+1$ components suffices. This support bound is
sharp. For fixed $d\ge1$ and uniform bounds on the values, reciprocals,
gradients and Laplacians of the densities, the sharp worst-case
sampling error for the minimum weighted curvature has order
$N^{-2/\min(n,d)}$ with $N$ test weights.
\end{abstract}

\section[The problem]{The problem and the classification}\label{sec:intro}

Suppose two densities give the same mass and the same horizon area.
Suppose also that the weighted scalar curvature is nonnegative for
both. Which intermediate mixtures preserve that sign? Above the Penrose bound, the good
parameters can form any prescribed closed subset of the segment
containing its endpoints. The mass, the area and both horizon conditions
can stay fixed along the entire segment.

There is a threshold in the number of parameters. On a
three-dimensional exterior, four densities can realize every closed
subset of their tetrahedron of mixture weights if the vertices need
not be good. With five densities, one can no longer remove an interior
point surrounded by a sphere of good parameters in the four-dimensional
simplex. A restriction on the intersection with each line through that
point intervenes. In higher parameter dimensions, planes of larger
dimension take the place of lines.

Here is the geometric setting. Write
\[
 k=n-2,\qquad a=\frac{k}{n-1},\qquad s=\frac{2}{a},
 \qquad \omega=|\Sphere^{n-1}|.
\]
On $M=\{y\in\R^n:r=|y|\ge1\}$ and $\Sigma=\{r=1\}$ put
\begin{equation}\label{eq:base}
 U=1+r^{-k},\qquad g=\ell^2 U^{4/k}\delta,\qquad \ell>0 ,
\end{equation}
where $\delta$ is the Euclidean metric. For a smooth positive density
$\rho$ let $f=-\log\rho$ and put
\begin{equation}\label{eq:metrics}
 \bar g=\rho^{2/(n-1)}g,\qquad
 S_f=R_g+2\Delta_g f-a|df|_g^2 .
\end{equation}
We use $\Delta=\Div\nabla$, and mean curvature is the trace with
normal pointing into the exterior. We require
\begin{equation}\label{eq:decay}
 \rho-1=O_2(r^{-k}),\qquad \Delta_g\rho\in L^1(M,g).
\end{equation}
The subscript means that taking one or two Euclidean derivatives
gains one or two powers of decay. The data of a density are
\[
 A(\rho)=\int_\Sigma\rho\dd A_g,\qquad
 m(\rho)=\mADM(\bar g),\qquad P(A)=\tfrac12(A/\omega)^a.
\]
The normalization of mass is that of McCormick \cite{McCormick}.
Section~\ref{sec:geometry} checks it in the coordinates used here.

\begin{definition}\label{def:outer}
The horizon conditions are $H_g-\partial_\nu f=0$ on $\Sigma$ and
outer minimization for the weighted area. In the latter condition the
filled unit ball minimizes perimeter for $\bar g$ among bounded sets
of finite perimeter containing that ball, with contact on $\Sigma$
counted. The metric can be extended to a collar inside the ball to
compute perimeter there. The choice has no effect. In the \emph{strict}
version, the filled ball is the only minimizer up to sets of measure
zero. In the \emph{weak} version, equality with other enclosures is
permitted. A density satisfying the horizon conditions is
\emph{admissible} if $S_f\ge0$ everywhere.
\end{definition}

For our main problem fix $A>0$ and $m\in\R$. We study
\begin{equation}\label{eq:family}
 \rho_\lambda=\sum_{i=0}^d\lambda_i\rho_i,\qquad
 \lambda\in\Delta^d=\{\lambda\in[0,1]^{d+1}:\textstyle\sum_i\lambda_i=1\}.
\end{equation}
All mixtures, even those with negative $S_f$ somewhere, must satisfy
\eqref{eq:decay}, the chosen horizon conditions, $A(\rho_\lambda)=A$
and $m(\rho_\lambda)=m$. A single scale $\ell$ is used for the entire
family. We classify the sets
\[
 C=\{\lambda\in\Delta^d\mid \rho_\lambda\text{ is admissible}\}.
\]
Thus a point outside $C$ fails a hypothesis of the comparison theorem.
The numerical inequality $m\ge P(A)$ itself is independent of the
parameter.

\subsection{The condition on slices}

Use the affine hull of the simplex as a copy of $\R^d$. Say that a
closed $C\subseteq\Delta^d$ satisfies the \emph{slice condition} if
for every $x\in\Delta^d\setminus C$ there exists an affine subspace
$L$ through $x$ such that
\begin{equation}\label{eq:slice}
 \operatorname{codim}L\le n,\qquad x\notin\conv(C\cap L).
\end{equation}
We take the convex hull of the empty set to be empty. If $d\le n$,
a singleton suffices. If $d>n$, the condition is exactly
$(d-n)$-semiconvexity in the sense of Osipchuk
\cite[Definitions 1--3]{Osipchuk}. A half-plane here is a half-space
in a specified affine plane. Semiconvexity concerns sets in Euclidean
space. It does not refer to a lower Hessian bound on a function.
We prove the identification in Section~\ref{sec:slices}.

\begin{theorem}[Choice of scale]\label{thm:free}
Suppose $3\le n\le7$ and $d\ge1$. Allow $\ell$ to be chosen. The
possible loci are as follows.
\begin{enumerate}
 \item For $m>P(A)$ they are precisely the closed sets satisfying
 \eqref{eq:slice}, in both horizon conventions.
 \item For $m=P(A)$ and weak outer minimization they are the same
 closed sets.
 \item For $m=P(A)$ and strict outer minimization they are the
 intersections of $\Delta^d$ with affine subspaces, including the
 empty intersection.
 \item For $m<P(A)$ only the empty locus occurs in either convention.
\end{enumerate}
For each realization the densities may be taken identical to a
common profile outside any preassigned open ball relatively compact
in $M^\circ$. The scale and profile can be fixed before choosing the
locus, the parameter dimension or the auxiliary smooth parameter
space in Theorem~\ref{thm:family}.
\end{theorem}

The common profile may differ from one. In particular the choice
of data may require changing the coefficient of the density at
infinity. It is the dependence on the mixture weights that is local.

\subsection{What changes if the scale is fixed?}

The reference data and convenient dimensionless coordinates are
\begin{equation}\label{eq:units}
 A_0=\omega\ell^{n-1}2^s,\qquad m_0=2\ell^k,\qquad
 \alpha=(A/A_0)^{1/s},\qquad D=\frac{m}{m_0}.
\end{equation}
Then $P(A)=m_0\alpha^2$. Denote the class of closed sets satisfying
\eqref{eq:slice} by $\mathscr C_n$, and the class of affine sections
by $\mathscr A$. We use $\{\varnothing\}$ for the class consisting
only of the empty set.

\begin{theorem}[Fixed scale]\label{thm:fixed}
With $3\le n\le7$ and $\ell$ fixed, the following table is exhaustive.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Data & Weak & Strict\\
\midrule
$\alpha>1,\ D>\alpha^2$ & $\mathscr C_n$ & $\mathscr C_n$\\
$\alpha>1,\ D=\alpha^2$ & $\mathscr C_n$ & $\{\varnothing\}$\\
$\alpha=1,\ D=1$ & $\mathscr A$ & $\mathscr A$\\
All other cases & $\{\varnothing\}$ & $\{\varnothing\}$\\
\bottomrule
\end{tabular}
\end{center}
In the first row the common-profile conclusion holds in any prescribed
ball as in Theorem~\ref{thm:free}. In the weak column of the second
row it suffices that the prescribed ball meet $1<r<\alpha^{2/k}$.
In that construction there are exactly two minimizing enclosures for
each mixture, the balls of radii $1$ and $\alpha^{2/k}$.
\end{theorem}

In particular, the increase of the weighted area over $A_0$ matters
even if one has the freedom to spend arbitrarily large mass. When
$A=A_0$ and $m>m_0$, no admissible density exists. This conclusion
uses a positive kernel and the normalization at infinity. It cannot
be read off from the Penrose bound.

\subsection{Simultaneous families}

Let $Z$ be a compact smooth manifold. A smoothly varying family
means that the vertex densities $\rho_i(t,y)$ are jointly smooth.
The conditions above hold at each $t\in Z$, with common constants
$A,m,\ell$. The admissible graph is
\[
 \Gamma=\{(t,\lambda)\in Z\times\Delta^d:
                    \rho_\lambda(t,\cdot)\text{ is admissible}\}.
\]
We write $C_t$ for the fibre. Smooth parameter dependence does not
force lower semicontinuity of these fibres.

\begin{theorem}[Simultaneous realization]\label{thm:family}
In Theorems~\ref{thm:free} and \ref{thm:fixed} the corresponding
classes of graphs are given by the following replacements.
\begin{enumerate}
 \item Replace $\mathscr C_n$ by the closed graphs $\Gamma$ whose
 every fibre satisfies \eqref{eq:slice}.
 \item Replace $\mathscr A$ by the graphs
 \begin{equation}\label{eq:kernel}
   \Gamma=\{(t,\lambda):G(t)\lambda=0\},
 \end{equation}
 where $G$ is a smooth family of positive semidefinite symmetric
 $(d+1)\times(d+1)$ matrices acting on barycentric columns.
 \item Replace $\{\varnothing\}$ by the class consisting only of
 the empty graph.
\end{enumerate}
The stated localization conclusions persist.
\end{theorem}

A closed graph with affine fibres may fail \eqref{eq:kernel}. We
give an example in Section~\ref{sec:assembly}. By contrast in the
first case the closed graph condition and the separate tests on the
fibres are sufficient, with no compatibility assumption on the choice
of separating planes.

\subsection{Other consequences}

Section~\ref{sec:prob} extends the problem to the entire space of
probability laws on a compact manifold. In that setting the logarithmic
gradient selects at most $n$ moment equations. We prove an exact
converse and a smooth-kernel version of \eqref{eq:kernel}. The
classification of test sets in Section~\ref{sec:testing} implies
that the laws on at most $n+1$ points constitute a sufficient test
set. In the cases corresponding to $\mathscr C_n$, any other
sufficient test set must approximate each of these laws. Thus even
when every mixture on at most $n$ points is good, some mixture on
$n+1$ points can fail.

A different consequence concerns equality. In Section~\ref{sec:source}
we show that positive scalar curvature at equality must be separated
from infinity by the supports of the minimizing perimeters. In
particular any real analytic density attaining equality is one,
whether or not one assumes strict minimization. The weak equality
constructions in this paper use smooth densities.

\subsection{Context and method}

The Riemannian Penrose inequality was proved in dimension three by
Huisken and Ilmanen for a connected horizon \cite{HI} and by Bray
in general \cite{Bray}. Bray and Lee proved the inequality in dimensions
below eight \cite{BrayLee}. For the geometric motivation and variants
see Bray and Chru\'sciel \cite{BC}. Our use of the inequality concerns a
least area that separates two ends. We reduce to smooth, harmonically
flat metrics and use only the inequality in those theorems.

Baldauf and Ozuch \cite{BO} studied mass and spinors on weighted
manifolds. Chu and Zhu \cite{CZ} developed a non-spin approach to
positive weighted mass. Law, Lopez and Santiago \cite{LLS} used the
conformal metric in \eqref{eq:metrics} to relate weighted and ordinary
mass. McCormick \cite[Theorems 1.2 and 1.5, Lemma 4.1]{McCormick}
identified the associated curvature and horizon hypotheses and
obtained the weighted Penrose inequality. Our question concerns
the geometry of the parameters satisfying those hypotheses, with
the numerical data fixed. Affine interpolation is in the density,
as opposed to the logarithm of the density or the conformal
factor with exponent $4/k$.

The choice of horizon in a rigidity statement deserves attention.
McCormick \cite[Definition 2.2]{McCormick} defines weighted outer
minimization by comparison with enclosing hypersurfaces. If minimization
permits ties, the weak equality example below has a Schwarzschild
region starting at the second minimizing sphere and has positive scalar
curvature somewhere between the two spheres. Thus rigidity extending
to the specified inner sphere cannot be inferred from the weak
hypotheses in Definition~\ref{def:outer}. We spell out the example
independently of the mixture construction. We distinguish a least-area
sphere from an outermost horizon throughout.

Related uses of conformal factors, capacity and the choice of horizon
include Freire and Schwartz \cite{FS} and Park \cite{Park}. The appended
regions in the near-equality analysis of Lee and Sormani \cite{LS} also
illustrate why continuation towards an inner boundary merits separate
attention. Their setting and convergence question differ from exact
equality with two smooth minimizing enclosures as considered here.

The proof of the classification has two main parts. First we derive
the limitations on mass, area and equality at fixed scale. We take
variations of a source away from the boundary. The derivatives of the
minimum enclosing area in these variations are determined by the
unperturbed minimizers. A harmonic function built from an average of
their perimeter measures detects the exposed part of the source.
Second, to construct the densities we encode each parameter
exclusion at a small spatial ball. The first derivative of an affine
perturbation supplies the square of a linear expression and its
Laplacian supplies a second, independently chosen affine expression.
The background scalar curvature handles the cutoff regions. This
permits infinitely many exclusions in one smooth family.

\section[Conformal geometry]{Conformal geometry and the reference data}\label{sec:geometry}

\subsection{Three equivalent curvature tests}

We first write the conformal changes independently of the
Schwarzschild model. If $g_1$ is a smooth metric and $h>0$, then
$g_2=h^{2/(n-1)}g_1$ has scalar curvature
\begin{align}
 h^{2/(n-1)}R_{g_2}
 &=R_{g_1}-2\Delta_{g_1}\log h-a|d\log h|_{g_1}^2 \nonumber\\
 &=R_{g_1}-2\frac{\Delta_{g_1}h}{h}
            +\beta\frac{|dh|_{g_1}^2}{h^2},
 \qquad \beta=2-a.
 \label{eq:transform}
\end{align}
Indeed the terms for $e^{2u}g_1$ are $-2(n-1)\Delta u$ and
$-(n-1)(n-2)|du|^2$ after multiplication by $e^{2u}$. Taking
$u=(\log h)/(n-1)$ gives \eqref{eq:transform}. The second
fundamental form changes by the addition of
$\partial_\nu u$ times the induced metric and an overall factor
$e^u$. Thus
\[
 H_{g_2}=h^{-1/(n-1)}(H_{g_1}+\partial_\nu\log h),\qquad
 dA_{g_2}=h\dd A_{g_1}.
\]
These formulae fix our sign conventions. See \cite{LP,McCormick}
for the conformal identities. For a fixed background $g_1$ we use
the operator
\begin{equation}\label{eq:t}
 \mathcal T_{g_1}(h)
 = hR_{g_1}-2\Delta_{g_1}h+\beta |dh|_{g_1}^2/h .
\end{equation}
The coefficient $\beta=n/(n-1)$ is positive. This fact is
essential to the sign of the local constructions.

On the exterior in \eqref{eq:base} we instead write
\[
 W=U\rho^{1/s},\qquad \bar g=\ell^2 W^{4/k}\delta,\qquad
 p=\frac{n+2}{k},\qquad c_n=\frac{4(n-1)}k=2s .
\]
Then
\begin{equation}\label{eq:conformal}
 R_{\bar g}=-\ell^{-2}c_n W^{-p}\Delta_\delta W,\qquad
 R_g=0 .
\end{equation}
We can therefore test curvature by any of the equivalent conditions
\[
 S_f\ge0,\qquad \mathcal T_g(\rho)\ge0,\qquad
 \chi:=-\Delta_\delta W\ge0.
\]
The linear expression in the last inequality is in the variable $W$.
It does not make the problem convex in $\rho$, since the conversion
involves the power $1/s$.

A Euclidean unit sphere has trace mean curvature $n-1$.
Consequently the minimality condition becomes the Robin equation
\begin{equation}\label{eq:Robin}
 \partial_r W=-\tfrac{k}{2}W\quad(r=1).
\end{equation}
The reference $U$ satisfies this condition. Equivalently the density
has zero normal derivative at the sphere. The area is
\begin{equation}\label{eq:area}
 A(\rho)=\ell^{n-1}\int_{\Sphere^{n-1}} W(1,\theta)^s\dd\Omega(\theta),
\end{equation}
where $d\Omega$ is the unit sphere measure. Here $W^s=U^s\rho$
is affine in the density.

\subsection{Mass, flux and decay}

We record a product identity used repeatedly. At unit scale write
$g_W=W^{4/k}\delta$. In Euclidean coordinates
$\sqrt{\det g_W}\,g_W^{ij}=W^2\delta^{ij}$. Hence
\begin{equation}\label{eq:prod}
 \Delta_{g_W}v=W^{-p}
 \left(\Delta_\delta(Wv)-v\Delta_\delta W\right).
\end{equation}
For a constant scale multiply the right side by $\ell^{-2}$.
Taking $W=U$ in this formula shows that
$\Delta_\delta(U\rho^{1/s})$ is integrable. Indeed
\[
 \Delta_g(\rho^{1/s})
   =s^{-1}\rho^{1/s-1}\Delta_g\rho
   +s^{-1}(s^{-1}-1)\rho^{1/s-2}|d\rho|_g^2.
\]
The first term is integrable by hypothesis. For the second we
have $|d\rho|_g^2=O(r^{2-2n})$ on the end, and $\rho$ is bounded
away from zero. The metric volume and Euclidean volume are
uniformly comparable. We also have $W-1=O_2(r^{-k})$ and
$\chi=O(r^{-n})$ pointwise. We use absolute integrability in addition
to this borderline pointwise estimate.

By the divergence theorem, the flux
\[
 \Phi(W)=\lim_{R\to\infty}\int_{|y|=R}\partial_r W\dd A_\delta
\]
exists. The mass in asymptotically Euclidean coordinates
$x=\ell y$ is
\begin{equation}\label{eq:mass}
 m(\rho)=-\frac{2\ell^k}{k\omega}\Phi(W).
\end{equation}
To check the constant, the ADM integral in these coordinates uses
$\partial_j\bar g_{ij}-\partial_i\bar g_{jj}$ with prefactor
$1/(2(n-1)\omega)$, in the convention of \cite{ADM,Bartnik}.
For a diagonal factor $W^{4/k}$ the difference is
$-(n-1)\partial_i(W^{4/k})$. Replacing $W^{4/k-1}$ by one
costs $O(R^{-k})$ in the integral. The change of radius contributes
$\ell^{n-1}$ from the area and $\ell^{-1}$ from the derivative.
In particular $W=1+D r^{-k}+O_2(r^{-k-1})$ gives $m=2\ell^kD$.

For clarity, subtract the mass of $g$ in \eqref{eq:mass}. The product
rule for $W=Ue^{-f/s}$ gives
\[
 m(\rho)-m_0=
 \frac{\ell^k}{(n-1)\omega}
 \lim_{R\to\infty}\int_{|y|=R}\partial_r f\, e^{-f}\dd A_\delta.
\]
All factors replaced by one or by $e^{-f}$ differ by $O(R^{-k})$.
This is the weighted flux convention of
\cite{LLS,McCormick}. Since $\partial_r f\,e^{-f}=-\partial_r\rho$,
the mass also respects finite affine combinations of normalized
densities. The pointwise curvature test is the essential nonlinear
requirement once the horizon conditions are fixed.

\subsection{The Kelvin extension}

The scale will be one until we return to the constructions. We retain
the letters $m$ and $A$ for the corresponding unscaled data.
For $y\ne0$ let $I(y)=y/|y|^2$. The full factor and source, denoted
by tildes, equal $W,\chi$ for $r\ge1$ and satisfy
\begin{equation}\label{eq:kelvin}
 \widetilde W(y)=r^{-k}W(I(y)),\qquad
 \widetilde\chi(y)=r^{-n-2}\chi(I(y))\qquad (r<1).
\end{equation}
The Kelvin rule for the Laplacian follows by differentiating
\eqref{eq:kelvin}, or from the standard Kelvin transform of
\cite{ABR}. At one the radial derivative from inside is
$-kW-\partial_r W$, which equals the derivative from outside by
\eqref{eq:Robin}. Tangential derivatives agree. In particular
$-\Delta_\delta\widetilde W=\widetilde\chi$ distributionally off zero
without any measure on the sphere.

Define the Newton potential
\[
 N\psi(y)=\frac1{k\omega}\int_{\R^n}|y-z|^{-k}\psi(z)\dd z.
\]
For the extended source we have
\begin{equation}\label{eq:integral}
 \int_{\R^n}|\widetilde\chi|
 =\int_{|z|>1}(1+|z|^{-k})|\chi(z)|\dd z<\infty.
\end{equation}
This uses the Jacobian $|z|^{-2n}$ of inversion. Together with
the boundedness of $\chi$ on the exterior it gives a finite potential
at all nonzero $y$.

\begin{lemma}[Positive representation]\label{lem:representation}
For every density satisfying \eqref{eq:decay} and minimality,
\begin{align}
 W(y)&=U(y)+N\widetilde\chi(y),\label{eq:rep}\\
 D&=1+\frac1{k\omega}
          \int_{|z|>1}(1+|z|^{-k})\chi(z)\dd z .
 \label{eq:D}
\end{align}
In particular, for an admissible density either $\rho\equiv1$ or
$\rho>1$ at every finite point of $M$ and $D>1$.
\end{lemma}

\begin{proof}
By \eqref{eq:decay} the function $\widetilde W-U$ is bounded near
zero with first derivatives $O(r^{-1})$. Its distributional negative
Laplacian equals $\widetilde\chi$ also across zero. In fact the
boundary terms in integration by parts at radius $\eps$ are
$O(\eps^{n-2})$ for a fixed smooth test function. The fundamental
solution identity gives the same equation for $N\widetilde\chi$
on $\R^n$, using local integrability and Fubini. See \cite{Evans}
for the distributional formula and Weyl's lemma.

This potential tends uniformly to zero at infinity. For $|y|=R$
the contribution from $|y-z|\ge R/2$ is $O(R^{-k})$ by
\eqref{eq:integral}. In the other region the source is $O(R^{-n})$
and the integral of the kernel without the source is $O(R^2)$.
The difference $\widetilde W-U-N\widetilde\chi$ is now harmonic
on all of $\R^n$ and vanishes at infinity, hence vanishes
identically. Integrating the source on concentric shells and
letting the inner radius decrease to zero gives
$\Phi(W)=-k\omega-\int\widetilde\chi$. This proves \eqref{eq:D}.
If $\chi\ge0$ is nonzero it is positive on an open subset of the
interior, so its potential is strictly positive everywhere on $M$.
If it vanishes identically, \eqref{eq:rep} gives $W=U$.
\end{proof}

Thus $\alpha\ge1$ is necessary for even one admissible parameter.
At $\alpha=1$ the sole candidate is the unit density, and then $D=1$.
This proves the assertion about the lower endpoint of the area
range, without using outer minimization or the Penrose inequality.

\section[Enclosing area]{Enclosing area and the mass comparison}\label{sec:perim}

For this section and the next all areas and masses are at unit scale.
Our goal is an inequality that is stable under a two-sided variation
of the source. Minimality at the inner sphere will be preserved,
but its outer minimization need not be.

\subsection{An infimum over enclosures}

Let $\mathcal E$ be the bounded finite-perimeter sets containing
$B_1(0)$ up to null sets. We use the Euclidean perimeter measure
$|D\mathbf1_E|$ and its representation by $\HH^{n-1}$ on the
reduced boundary $\partial^*E$. Put
\begin{equation}\label{eq:inf}
 J_W(E)=\int W^s\dd |D\mathbf1_E|,\qquad
 I(W)=\inf_{E\in\mathcal E}J_W(E).
\end{equation}
This letter $I$ with argument a factor denotes an infimum, while
$I(y)$ on spatial points denotes inversion. All the perimeter measures
in \eqref{eq:inf} are supported on $M$. We use the compactness,
lower semicontinuity, slicing and Gauss--Green theorems for sets of
finite perimeter \cite{AFP,Maggi}. For example, lower semicontinuity
with a continuous positive weight on a common compact set follows
from the open-set inequality for perimeter by integration over
superlevel sets of the weight.

\begin{lemma}[Truncation]\label{lem:truncation}
Suppose $W>0$ is smooth on $M$ with $W-1=O_1(r^{-k})$.
The infimum $I(W)$ is attained. All minimizers are contained, up to
null sets, in one fixed ball. The radius can be chosen uniformly for
factors with a common $O_1$ bound on a common end.
\end{lemma}

\begin{proof}
Write $e_r=y/r$. Outside a large fixed ball the vector field
$Y=W^s e_r$ satisfies
\[
 \Div_\delta Y=\frac{n-1}{r}W^s+sW^{s-1}\partial_r W>0.
\]
For almost every larger $R$, apply Gauss--Green to $E\setminus B_R$.
The flux through the new inner cut is minus the weighted area of
$E$ on $\partial B_R$, using the slice trace. The old flux is no
larger than the perimeter removed. Consequently
\[
 J_W(E)-J_W(E\cap B_R)\ \ge\
 \int_{E\setminus B_R}\Div_\delta Y\dd y .
\]
This gives strict improvement whenever the part removed has positive
volume. We may truncate a minimizing sequence by choosing good
radii in a fixed interval of length one beyond the large ball.
The same argument confines any minimizer. On the resulting compact
set $W$ has a positive lower bound, so the Euclidean perimeter of
the sequence stays bounded. Compactness in $L^1$ gives a subsequence
converging to the indicator of an enclosure. Lower semicontinuity gives
attainment.
\end{proof}

\begin{lemma}[Convergence of minimizing boundaries]\label{lem:convergence}
Suppose $E_j$ are confined to a common ball, $J_W(E_j)\to I(W)$,
and $\mathbf1_{E_j}\to\mathbf1_E$ in $L^1$. Then $E$ minimizes and
\[
 |D\mathbf1_{E_j}|\ \rightharpoonup\ |D\mathbf1_E|
\]
weakly against continuous functions on that ball.
\end{lemma}

\begin{proof}
For every nonnegative continuous $\phi$ the lower bound for the
limit inferior of the integrals with weight $\phi W^s$ is the integral
for $E$. In particular $J_W(E)=I(W)$. Apply the same inequality
with $\|\phi\|_\infty-\phi$ to obtain the reverse bound for the limit
superior. Division by the positive continuous $W^s$ on the annulus
of interest yields the assertion.
\end{proof}

The following calibration will verify outer minimization directly in
our examples. It also gives exact information on uniqueness.

\begin{lemma}[Radial calibration]\label{lem:radial}
Suppose $W(1,\theta)=2\alpha$ and for $r\ge1$
\begin{equation}\label{eq:radial}
 W(r,\theta)\ge2\alpha r^{-k/2}.
\end{equation}
Then $I(W)=\omega(2\alpha)^s$. If equality in
\eqref{eq:radial} occurs precisely on a finite list of whole concentric
spheres, the minimizing sets are exactly the balls they bound.
\end{lemma}

\begin{proof}
The vector field $X=(2\alpha)^s r^{1-n} e_r$ has divergence zero
away from the origin and flux $\omega(2\alpha)^s$ across any sphere.
Integrating on the region outside a small interior ball and inside
$E$ gives
\[
 \omega(2\alpha)^s
  =\int_{\partial^*E}X\cdot\nu_E\dd\HH^{n-1}
  \le \int_{\partial^*E}W^s\dd\HH^{n-1}
\]
by $ks/2=n-1$. The unit ball gives equality. Any minimizer must
have perimeter concentrated where \eqref{eq:radial} is an equality
and have $\nu_E=e_r$ almost everywhere for that perimeter.
Its indicator has zero distributional derivative on each open
annulus between consecutive equality spheres. It is constant there
almost everywhere, since those annuli are connected. Starting with
value one inside the first sphere and ending at zero, it may only
jump downwards because of the normal condition. Thus there is one
jump, and conversely a ball at any listed radius minimizes.
\end{proof}

\subsection{The inequality needed for variations}

\begin{proposition}[Comparison for the infimum]\label{prop:comparison}
Let $3\le n\le7$. Assume $W-1=O_2(r^{-k})$, $W>0$,
\eqref{eq:Robin}, and $\chi=-\Delta_\delta W\in L^1$ with
$\chi\ge0$. Then
\begin{equation}\label{eq:penrose}
 m(W):=-\frac{2}{k\omega}\Phi(W)
 \ \ge\ P(I(W)).
\end{equation}
In particular if the unit sphere minimizes, $D\ge\alpha^2$.
\end{proposition}

\begin{proof}
First assume the source is compactly supported in $M^\circ$.
The Kelvin extension $\widetilde W$ gives a smooth metric
$\widetilde W^{4/k}\delta$ on $\R^n\setminus\{0\}$ reflected
isometrically in the sphere. Indeed in a neighbourhood of the sphere
the extended factor is distributionally harmonic, hence smooth.
Both ends are complete and harmonically flat by \eqref{eq:rep},
inversion and the compact support. The scalar curvature is nonnegative.
Let $J$ be the infimum of areas of smooth compact separators, meaning
boundaries of sets containing the end at zero and missing the end at
infinity outside a compact region.

We explain the standard least-area application of the Riemannian
Penrose inequality \cite{Bray,BrayLee}. Minimize perimeter among
finite-perimeter separators that equal the full inside end near zero
and are empty near infinity. The truncation in Lemma~\ref{lem:truncation}
applies on both ends, using the complement on the inside end in
inverted coordinates. Thus one can restrict to changes in a fixed
compact annulus. Compactness and lower semicontinuity give a minimizing
set. It minimizes also against all compact variations without the
annular constraint, since the infimum was over all separators.
The codimension-one regularity theorem for locally minimizing
boundaries in a smooth metric, including the singular dimension
bound $n-8$, gives a smooth compact minimal boundary here. We use
the usual regularity theory as in \cite{Simon,Giusti,BrayLee}.
In particular this minimizer has area $J$ and is outer minimizing.
Every smooth enclosing competitor viewed from the distinguished end
is another separator. The hypotheses of the inequality in
\cite[Theorem 1.3]{BrayLee} hold, giving $m(W)\ge P(J)$.
The same conclusion follows by using an outermost area-minimizing
enclosure of the minimizing boundary. No rigidity conclusion is used.

We next show $J\ge I(W)$. For any smooth separator, choose a smooth
function $v$ from zero near the inside end to one near the outside
end with total variation at most its area plus $\eps$. Such a function
is given by a monotone transition in a shrinking signed-distance
collar of the separator. Its variation tends to the area by the
tubular coordinate formula. On $M$ set
\[
 u(y)=v(y)-v(I(y)).
\]
It vanishes at the unit sphere and equals one near infinity.
Reflection is isometric, so the integral of $|du|$ on the exterior
for the metric $g_W$ is at most the total variation of $v$ on the
double. By coarea the former integral is at least the integral of
the areas of $u^{-1}(t)$ for $0<t<1$. Almost every such level is
regular and gives the boundary of an enclosure by adjoining the
filled unit ball to $\{u<t\}$. Its area is at least $I(W)$.
Letting $\eps$ decrease to zero and taking the infimum proves
the claim.

Finally let $0\le\chi_j\le\chi$ be smooth cutoffs of the exterior
source with compact support in $M^\circ$, tending pointwise to
$\chi$ there. Define
\[
 W_j=U+N\widetilde\chi_j.
\]
The symmetry of the source implies Kelvin symmetry of its potential.
One way to see this is to change variables by inversion in the
potential and use
$|I(y)-I(z)|=|y-z|/(|y||z|)$. Hence $W_j$ satisfies
\eqref{eq:Robin}. Its mass converges to that of $W$ by
\eqref{eq:D} and dominated convergence. The representation in
Lemma~\ref{lem:representation} used exactly the hypotheses of the
present proposition.

For the areas we need uniform convergence throughout $M$. For
$0<h<1/2$ and $y\in M$, the contribution to the potential
difference from $|y-z|<h$ is bounded by $C h^2$ uniformly in $j$
because the extended source is bounded on $|z|\ge1/2$. The
remaining contribution is bounded by
$C h^{-k}\|\widetilde\chi-\widetilde\chi_j\|_{1}$. Taking $h$ small
and then $j$ large proves uniform convergence. Since $W_j,W\ge1$
on $M$, their area densities are uniformly comparable with ratio
tending to one. This implies $I(W_j)\to I(W)$ even though the
minimizers can move. Passing to the limit proves \eqref{eq:penrose}.
\end{proof}

One reason for proving Proposition~\ref{prop:comparison} in this
form is that applying a Penrose inequality directly with the original
area along a perturbation could presume stability of the enclosing
property. The infimum formulation moves that question into elementary
compactness and a one-sided derivative.

\section[Equality and sources]{A source variation at equality}\label{sec:source}

Continue at unit scale. Let $W$ be as in
Proposition~\ref{prop:comparison} and suppose
\begin{equation}\label{eq:minimum}
 m(W)=P(I(W)).
\end{equation}
For now, the unit sphere need not itself minimize. Let $\mathcal M$
be the collection of Euclidean perimeter measures of the minimizers
in \eqref{eq:inf}. These form a weakly compact set of finite measures
on a fixed closed annulus by Lemmas~\ref{lem:truncation} and
\ref{lem:convergence}. Define the closed set
\[
 K=\overline{\bigcup_{\mu\in\mathcal M}\spt\mu}.
\]
Write $\mathcal U$ for the unbounded component of $M^\circ\setminus K$.
This is well defined since $K$ is compact and $M$ has one end.

\begin{theorem}[Vanishing on the exposed region]\label{thm:exposed}
Under \eqref{eq:minimum}, $\chi=0$ on $\mathcal U$. In particular
$W$ is harmonic near infinity. If the unit sphere is strictly outer
minimizing, $W=U$ throughout $M$. The same conclusion holds if $W$
is real analytic in the interior, even with ties.
\end{theorem}

We prove this using the mass derivative of each compact source
variation. The main point is that in the presence of several minimizers
one average of their boundary measures gives all the required
derivatives simultaneously.

\subsection{The derivative of the minimum area}

For $\chi=-\Delta_\delta W$ set $O=\{y\in M^\circ:\chi(y)>0\}$.
For any real $\varphi\in C_c^\infty(O)$ form the signed potential
\[
 V_\varphi=N\widetilde\varphi,\qquad
 W_t=W+tV_\varphi .
\]
For sufficiently small $|t|$, both signs are allowed. The source of
$W_t$ on the exterior is $\chi+t\varphi\ge0$, by a positive lower
bound on the compact support. Its extended source is nonnegative as
well. Thus $W_t\ge U$ from the potential representation. The harmonic
potential near the sphere obeys the Robin condition, and on the end
$V_\varphi=O_2(r^{-k})$. Proposition~\ref{prop:comparison} applies
to every such $W_t$.

\begin{lemma}[One-sided derivatives]\label{lem:derivatives}
Put $I_t=I(W_t)$ and
\[
 B_\varphi(\mu)=s\int W^{s-1}V_\varphi\dd\mu .
\]
Then
\[
 \lim_{t\downarrow0}\frac{I_t-I_0}{t}
  =\min_{\mu\in\mathcal M} B_\varphi(\mu),\qquad
 \lim_{t\uparrow0}\frac{I_t-I_0}{t}
  =\max_{\mu\in\mathcal M} B_\varphi(\mu).
\]
\end{lemma}

\begin{proof}
The factors are uniformly comparable to $W$ with ratio
$1+O(|t|)$, so $I_t\to I_0$. For any unperturbed minimizer $E$,
using $E$ as a competitor at $t$ gives
\[
 I_t\le I_0+tB_\varphi(|D\mathbf1_E|)+O(t^2).
\]
For $t>0$ this gives the required upper bound on the quotient.
Conversely choose a minimizer $E_t$ of $J_{W_t}$. The truncation
lemma confines all such sets to a common ball. The factors have a
common positive lower bound, so the Euclidean perimeters stay
bounded. The expansion of $(W+tV_\varphi)^s$ has a uniform second
derivative bound on this ball intersected with $M$. Therefore
\[
 I_t\ge I_0+tB_\varphi(|D\mathbf1_{E_t}|)-O(t^2).
\]
Here $B_\varphi$ is evaluated by the same integral on the new
measures. Since $J_W(E_t)\to I_0$, every sequence with $t\to0$
has a subsequence with perimeter measures converging to a member
of $\mathcal M$. This gives the lower bound on the right derivative.
Replace $\varphi$ by $-\varphi$ to obtain the left derivative.
\end{proof}

This is the minimum version of the envelope formula associated with
Danskin \cite{Danskin}. Compactness of the weighted perimeter
measures is what justifies its use here.

\subsection{A single average for all variations}

The mass derivative from \eqref{eq:D} is
\begin{equation}\label{eq:derivmass}
 b_\varphi=\frac{2}{k\omega}
   \int_{M}(1+|z|^{-k})\varphi(z)\dd z.
\end{equation}
By \eqref{eq:minimum}, the inequality for $W_t$ and
Lemma~\ref{lem:derivatives}, we have
\begin{equation}\label{eq:interval}
 \min_{\mathcal M} B_\varphi\ \le\
 \frac{b_\varphi}{P'(I_0)}
 \ \le\ \max_{\mathcal M} B_\varphi .
\end{equation}
Here $I_0>0$, for instance by $W\ge U$ and
Lemma~\ref{lem:radial} with $\alpha=1$. The signs in
\eqref{eq:interval} use both the positive and negative variations.

\begin{lemma}\label{lem:average}
There is a positive finite measure $\sigma$ supported on $K$ such that
\begin{equation}\label{eq:measure}
 b_\varphi=P'(I_0)s\int W^{s-1}V_\varphi\dd\sigma
 \quad\text{for every }\varphi\in C_c^\infty(O).
\end{equation}
It may be taken in the weakly closed convex hull of $\mathcal M$.
\end{lemma}

\begin{proof}
The weakly closed convex hull is compact. Indeed all the measures
are positive with uniformly bounded masses on a compact annulus,
so one can apply weak-star compactness in the dual of its continuous
functions. The property of being supported on $K$ passes to this
closure. Prescribe finitely many directions $\varphi_1,\ldots,\varphi_h$.
Map the compact convex set to $\R^h$ by the corresponding
functionals $B_{\varphi_i}$. If the vector with entries
$b_{\varphi_i}/P'(I_0)$ lay outside the image, strict separation would
give coefficients $c_i$ contradicting \eqref{eq:interval} for
$\sum_i c_i\varphi_i$. Hence each finite set of equations in
\eqref{eq:measure} has a simultaneous solution. The equations are
closed conditions and compactness gives one solution for all
directions. We use only elementary finite-dimensional separation and
weak-star compactness here, as in \cite{Rockafellar,Rudin}.
\end{proof}

\subsection{Harmonic continuation}

For $y,z\in M$ the kernel arising from changing variables on the
inverted side is
\begin{equation}\label{eq:kernelnewton}
 \mathcal K(y,z)=
 |y-z|^{-k}+|z|^{-k}|y-I(z)|^{-k}.
\end{equation}
For fixed $y$ the second summand is also
$|y|^{-k}|z-I(y)|^{-k}$. This follows by comparing the squares
of the distances after multiplication by the respective squared
norms. The latter form exhibits harmonicity in $z$ away from $I(y)$.
In particular, for $y$ on $\Sigma$ both summands agree.

\begin{proof}[Proof of Theorem~\ref{thm:exposed}]
Let $\sigma$ be as in Lemma~\ref{lem:average}. On $\mathcal U$
define
\[
 T(z)=s P'(I_0)
       \int_{K} W(y)^{s-1}\mathcal K(y,z)\dd\sigma(y).
\]
On each compact subset of $\mathcal U$ both poles in the $z$
variable remain at positive distance, uniformly over $y\in K$.
Hence $T$ is harmonic. Also $T(z)=O(|z|^{-k})$ at infinity because
$K$ is bounded and $|y|\ge1$ there.

Suppose $O\cap\mathcal U$ were nonempty. Against every smooth test
function supported in that open set, substitute
\[
 V_\varphi(y)=\frac1{k\omega}
        \int_M\mathcal K(y,z)\varphi(z)\dd z
\]
into \eqref{eq:measure} and use \eqref{eq:derivmass}.
Fubini's theorem applies by the separation of supports. It follows
that, pointwise on $O\cap\mathcal U$,
\[
 T(z)=2(1+|z|^{-k}).
\]
Both sides are harmonic on the connected open set $\mathcal U$.
By unique continuation for harmonic functions \cite{ABR}, the
identity holds on all of $\mathcal U$. This contradicts the limits
at infinity. Thus $\chi=0$ throughout $\mathcal U$.

In the strict case the only perimeter measure is that of the unit
sphere, so $\mathcal U=M^\circ$. In the real analytic case $\chi$
is real analytic and vanishes on a neighbourhood of infinity, hence
on all of the connected interior. In either case
Lemma~\ref{lem:representation} gives $W=U$.
\end{proof}

\begin{corollary}\label{cor:rigidity}
For any scale, an admissible density with $m=P(A)$ and strictly
outer minimizing boundary is the unit density. If an admissible
density with $m=P(A)$ is nonconstant, the support of the union of
the minimizing boundaries, with closure, separates every point of
positive scalar curvature outside that closure from infinity.
\end{corollary}

\begin{proof}
Rescale to $\ell=1$. The mass and $P(A)$ scale identically. Outer
minimization gives $I(W)=A$, so the theorem applies. Positivity of
the scalar curvature of $\bar g$ is equivalent to positivity of
$\chi$ by \eqref{eq:conformal}.
\end{proof}

The second assertion concerns the union of the supports. It does not
assert that every minimizing boundary encloses the source. In fact
our weak equality construction will have positive scalar curvature
strictly outside the unit sphere.

\section[Radial profiles]{Radial profiles at fixed mass and area}\label{sec:radial}

We now construct the comparison factors. No approximation of the
desired data will be necessary. The dimensionless variables
$\alpha,D$ in \eqref{eq:units} account for scaling, so we continue
calculations at unit scale. We restore $\ell$ by multiplication of the
metric by $\ell^2$. This preserves signs, minimality and minimizers,
and multiplies area by $\ell^{n-1}$ and mass by $\ell^k$.

\subsection{The two line segments}

Write $z=r^{-k}$. A radial factor $W(y)=w(z)$ satisfies
\begin{equation}\label{eq:radialeq}
 -\Delta_\delta W=-k^2 r^{-2k-2}w''(z),\qquad
 r^{n-1}W^s=(w(z)/\sqrt z)^s .
\end{equation}
The first formula uses harmonicity of $z$ and the second uses
$ks=2(n-1)$. Thus concavity of $w$ enforces nonnegative scalar
curvature, while the lower obstacle $2\alpha\sqrt z$ for $w$ enforces
outer minimization. We seek
\begin{equation}\label{eq:ends}
 w(z)=1+Dz\ \text{ near }0,\qquad
 w(z)=\alpha(1+z)\ \text{ near }1.
\end{equation}
These two formulae give the prescribed mass, the prescribed area
and the Robin condition.

Suppose $\alpha>1$, $D\ge\alpha^2$. The piecewise affine candidate is
\begin{align}
 w_0(z)&=\min\{1+Dz,\ \alpha(1+z)\},\label{eq:w0}\\
 z_*&=\frac{\alpha-1}{D-\alpha}\in(0,1).
\end{align}
The smaller term changes at $z_*$. Both terms lie above the obstacle.
Indeed
\begin{align*}
 1+Dz-2\alpha\sqrt z
  &=(1-\alpha\sqrt z)^2+(D-\alpha^2)z,\\
 \alpha(1+z)-2\alpha\sqrt z
  &=\alpha(1-\sqrt z)^2 .
\end{align*}
For $D>\alpha^2$ there is equality only at $1$. For $D=\alpha^2$
there is one further contact $z_e=\alpha^{-2}$, and
$z_e<z_*=\alpha^{-1}<1$. In either case the gap is strict near the
corner. Since smoothing a concave function can decrease it, this
location of the gap is useful.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=9cm,y=1.12cm]
\draw[-{Stealth},ink] (0,0) -- (1.09,0) node[right] {$z$};
\draw[-{Stealth},ink] (0,0) -- (0,4.55) node[above] {$w$};
\fill[vir!9] (.42,0) rectangle (.58,4.15);
\draw[ochre,very thick,domain=0:1,samples=100,variable=\t]
 plot ({\t*\t},{4*\t});
\draw[ink,very thick] (0,1) -- (.5,3) -- (1,4);
\draw[vir,densely dashed] (.25,0) node[below] {$1/4$} -- (.25,2);
\draw[vir,densely dashed] (.5,0) node[below] {$1/2$} -- (.5,3);
\draw[vir,densely dashed] (1,0) node[below] {$1$} -- (1,4);
\fill[vir] (.25,2) circle (2pt) (1,4) circle (2pt);
\node[ink,above left] at (.24,1.96) {\small $1+4z$};
\node[ink,above left] at (.89,3.78) {\small $2(1+z)$};
\node[ochre,below right] at (.59,3.03) {\small $4\sqrt z$};
\end{tikzpicture}
\caption{The equality profile before smoothing for $\alpha=2$,
$D=4$. The shaded interval permits smoothing while leaving the two
contacts unchanged. Infinity is on the left and the chosen boundary
on the right.}
\label{fig:contact}
\end{figure}

\subsection{Two equal-area enclosures}

An explicit smooth example is useful before the general profile
construction. Take $\alpha=2$ and $D=4$ as in
Figure~\ref{fig:contact}. Let $\eta$ be a nonnegative smooth even
bump of integral one supported on $[-1,1]$ and positive on the
interior, for instance a constant multiple of
$\exp[-1/(1-u^2)]$ there. Write $\eta_h(u)=h^{-1}\eta(u/h)$, and
define
\[
 \xi(u)=\tfrac12\eta_h(u-3h)+\tfrac12\eta_h(u+3h),
 \qquad h=10^{-3}.
\]
Extend $w_0$ by the same minimum of affine functions to the real
line and put $w=\xi*w_0$. The kernel has zero first moment, so
$w=w_0$ outside $[1/2-4h,1/2+4h]$. On this interval the
two differences in the preceding display of squares are both larger
than $0.1$. In fact $\sqrt z\in(0.70,0.72)$ and one can use
$0.4^2$ and $2(0.28)^2$ as lower bounds. The change in $w_0$ is at
most $16h$ by its Lipschitz constant. Hence the contact set is
unchanged. Distributional differentiation gives
\[
 -w''(z)=2\xi(z-1/2).
\]
It is positive on two intervals separated by an open affine region.
This produces a smooth metric with nonnegative scalar curvature
which is positive on two annuli.

The density is $\rho=(w(r^{-k})/U)^s$. It satisfies the required
asymptotics and minimality. The area at unit scale is $\omega4^s$
and the mass is $8$. Indeed
$P(\omega4^s)=4^{sa}/2=8$. By Lemma~\ref{lem:radial} the only
minimizers are the balls of radii $1$ and $4^{1/k}$. The metric
beyond the second sphere is exactly
$(1+4r^{-k})^{4/k}\delta$. The conformal comparison metric on the
whole chosen exterior cannot be isometric to a Schwarzschild
exterior, since its scalar curvature is positive somewhere.

This example also illustrates a distinction between strict outer
minimization and local stability. The comparison factor is a
constant multiple of $U$ near the chosen sphere. In particular the
area of the nearby coordinate spheres increases strictly on the
exterior side. The failure of uniqueness is caused by an enclosure
a positive distance away. There is no contradiction with rigidity
stated only for the region beyond an outermost horizon.

\subsection{Placing a prescribed harmonic region}

The example located the interval with zero second derivative near
the corner. At fixed $\alpha,D$ we shall need an interval around
a prescribed point $z_0$, possibly far from $z_*$. We may arrange
this by specifying the measure $-w''$ through two moments.

\begin{lemma}[Profile with a prescribed interval]\label{lem:profile}
Assume $\alpha>1$ and $D\ge\alpha^2$. Put $z_b=0$ if
$D>\alpha^2$ and $z_b=\alpha^{-2}$ at equality. Given any
$z_0\in(z_b,1)$ there is a smooth concave $w$ on $[0,1]$
satisfying \eqref{eq:ends} with
\begin{enumerate}
 \item $w'\ge\alpha$ and $w\ge2\alpha\sqrt z$, with equality in
 the second inequality exactly at the contacts of $w_0$,
 \item $w''=0$ in an open interval containing $z_0$,
 \item $-w''>0$ on two open subintervals of $(z_b,1)$, one to
 either side of that interval.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $M_1=D-\alpha>0$. Use a smooth probability density $\gamma$
compactly supported in $(z_b,1)$ of mean $z_*$ to define
\begin{equation}\label{eq:moment}
 w(z)=1+Dz-M_1\int_0^1(z-u)_+\gamma(u)\dd u .
\end{equation}
Here $v_+=\max(v,0)$. Below the support this equals $1+Dz$.
Above the support it equals $1+Dz-M_1(z-z_*)=\alpha(1+z)$.
Also $-w''=M_1\gamma$ and $w'$ decreases from $D$ to $\alpha$.

Choose a compact interval $J\subset(z_b,1)$ whose interior contains
$z_*$ and $z_0$. Let
\[
 \delta_J=\min_{z\in J}\big(w_0(z)-2\alpha\sqrt z\big)>0.
\]
A probability density supported in $J$ of mean $z_*$ gives $w=w_0$
off $J$ and satisfies
\[
 \|w-w_0\|_\infty
 \le M_1\int_J|u-z_*|\gamma(u)\dd u.
\]
This follows from the unit Lipschitz bound in $u$ for the integrand
of \eqref{eq:moment} and the formula for $w_0$ with point mass
at $z_*$. It suffices to make the last bound less than
$\delta_J/2$.

If $z_*=z_0$, take two equal even bumps centred at $z_*\pm h$ of
radius $h/3$ for small $h$. If $z_*\ne z_0$, first choose two
probability bumps in $J$ narrowly centred to either side of $z_0$
and disjoint from a neighbourhood of $z_0$. Call their average
$\gamma_0$, with mean $u_0$. Assign them a total weight $\theta>0$.
For the remaining weight $1-\theta$ take a narrow even probability
bump at
\[
 u_1=\frac{z_*-\theta u_0}{1-\theta}.
\]
As $\theta\downarrow0$ this centre approaches $z_*$ and stays away
from $z_0$. With small enough weight and radius the new bump is in
$J$, leaves a gap about $z_0$ and gives the required first absolute
moment bound. The two originally chosen bumps give the last
condition of the lemma. This constructs $\gamma$ with the desired
mean and completes the proof.
\end{proof}

\subsection{Failure of the numerical conditions}

We will need to realize the empty graph even for data which cannot
belong to a single admissible density. Here is a direct construction
valid for all $\alpha>0$, $D\in\R$.

\begin{lemma}\label{lem:empty}
For any data at fixed scale there is a normalized density with those
data, minimal boundary and strict outer minimization which fails
$S_f\ge0$.
\end{lemma}

\begin{proof}
Use $w=\alpha(1+z)$ near $1$ and $w=1+Dz$ near $0$.
Both dominate $2\alpha\sqrt z$ strictly on a sufficiently small
interval $(0,\eps)$, for the second function by its limit one.
Choose a smooth cutoff changing from the second formula to the
first within that interval. The convex interpolation retains the
strict inequality for $0<z<1$. This already gives a positive factor
and a unique minimizing enclosure by Lemma~\ref{lem:radial}.

In a compact interval of $(\eps,1)$ add a sufficiently small smooth
nonzero bump with second derivative positive somewhere. The strict
obstacle gap persists and $w''>0$ somewhere because the old factor
was affine there. By \eqref{eq:radialeq} and \eqref{eq:conformal}
the curvature test fails. The density $(w/U)^s$ is constant near
the boundary and is the $s$th power of a quotient of positive
harmonic factors on the end. For the quotient $v=w/U$ we have
$\Delta_g v=0$ there by \eqref{eq:prod} and
$|dv|_g^2=O(r^{2-2n})$. Hence $\Delta_g(v^s)$ is integrable, and
\eqref{eq:decay} follows. All later constructions with the same end
formula have this property as well.
\end{proof}

The last bump is unnecessary if the numerical conditions themselves
exclude nonnegative curvature. Including it makes the empty graph
available with the same strictness for every choice of data.

\section[Separating tests]{Affine slices and separating tests}\label{sec:slices}

We now separate the parameter geometry from the construction on
$M$. Although the proof starts with a local obstruction, the
separation margin obtained below will suffice for global smooth
realizations.

\subsection{Why the codimension is the spatial dimension}

At a fixed $y$ the map $\lambda\mapsto\mathcal T_g(\rho_\lambda)(y)$
is continuous and convex. Indeed $(u,v)\mapsto |v|^2/u$ is convex
for $u>0$, as follows either from Cauchy--Schwarz or the identity
\[
 \frac{|v|^2}{u}=\sup_b (2\langle b,v\rangle-u|b|^2).
\]
The inner product here is on $T_y^*M$. The admissibility condition
is a superlevel condition. Its failure at a particular $y$ therefore
cuts out an open convex subset of the simplex. Arbitrary unions of
open convex sets could remove every open set. The following argument
uses the more special form of these functions.

\begin{proposition}\label{prop:slice}
The locus of nonnegative $S_f$ in a finite affine density family on
any $n$-dimensional Riemannian manifold satisfies \eqref{eq:slice}
and is closed relative to the simplex. In a smooth parameter family
the graph is closed.
\end{proposition}

\begin{proof}
Closedness follows by intersecting the closed inequalities at all
spatial points, including the boundary if present. Take an excluded
parameter $x$ and choose $y$ with $\mathcal T_g(\rho_x)(y)<0$.
Put $b=d\log\rho_x(y)$. The equations
\begin{equation}\label{eq:gradient-slice}
 (d\rho_\lambda-\rho_\lambda b)(y)=0
\end{equation}
are at most $n$ scalar affine equations containing $x$. On their
solution space intersected with the simplex the curvature expression
becomes
\[
 \big(\rho_\lambda R_g-2\Delta_g\rho_\lambda
                    +\beta \rho_\lambda |b|_g^2\big)(y).
\]
It is affine, negative at $x$ and nonnegative throughout the good
part of this section. Hence $x$ is outside its convex hull.
\end{proof}

If weak horizon inequalities were also tested separately for each
parameter, a failure of minimality or of any one enclosure test
would give a separating affine expression already on the full
parameter space. Indeed $\rho H_g+\partial_\nu\rho$ is affine,
and so is the difference between any two fixed weighted areas.

\begin{proposition}\label{prop:half}
For $d>n$, a closed subset of $\Delta^d$ satisfies \eqref{eq:slice}
if and only if every point outside it in $\R^d$ lies in a closed
$(d-n)$-dimensional half-plane disjoint from the set. The point
may be required to lie on the boundary of the half-plane.
\end{proposition}

\begin{proof}
Given \eqref{eq:slice}, shrink the plane through $x$ to dimension
$d-n$. The convex hull of the intersection is compact in the
smaller plane by finite-dimensional convexity
\cite{Rockafellar,Schneider}. If nonempty it admits strict affine
separation from $x$ within that plane. The closed half-plane on
the side away from the hull, bounded by the parallel hyperplane
through $x$, works. If the intersection is empty the same choice
is arbitrary. For $x$ outside the simplex one may first separate
from the whole simplex and then restrict to a $(d-n)$-plane on
which the separating functional is nonconstant.

Conversely the intersection of the set with the containing plane
lies on the strictly opposite side of the bounding hyperplane.
Its convex hull misses $x$. If one uses an open half-plane containing
$x$ in its relative interior, one may first take the smaller closed
half-plane with boundary through $x$. This also explains the
equivalence with the conventions in \cite{Osipchuk}. Related
generalized hulls occur in shadow problems \cite{ZVS}.
\end{proof}

\subsection{Strict separation with bounded coefficients}

The geometry of the local perturbations will supply constants
\[
 0<q\le Q,\qquad 0<b\le B.
\]
For affine maps $X:\R^d\to\R^n$ and $L:\R^d\to\R$ put
\begin{align}
 F(X,L)&=q|X|^2-B L_++b L_-,\label{eq:F}\\
 J(X,L)&=Q|X|^2-b L_++B L_- .\label{eq:J}
\end{align}
Here $L_\pm=\max(\pm L,0)$. We suppress an evaluation at the
mixture parameter when it is unambiguous. These are the lower and
upper bounds, respectively, for
\[
 X^{\mathsf T}T X-cL,\qquad
 q\,\mathrm{Id}\le T\le Q\,\mathrm{Id},\qquad b\le c\le B .
\]
The matrix and scalar may vary over the spatial ball.

\begin{lemma}[Two strict margins]\label{lem:separate}
Let $C$ be a compact subset of the simplex and $x$ a point
admitting a slice as in \eqref{eq:slice}. For any constants as above
there are affine $X,L$ with rational coefficients in standard simplex
coordinates and a rational $\delta_0>0$ such that
\begin{equation}\label{eq:margin}
 F(X,L)>\delta_0\ \text{on }C,\qquad J(X,L)(x)<-\delta_0 .
\end{equation}
\end{lemma}

\begin{proof}
Write the affine subspace as the zero set of $X$, adding zero
components if necessary. Strict separation in that subspace and
extension of an affine function to the ambient affine hull give $L$
positive at $x$ and strictly negative on $C\cap\{X=0\}$. For
empty intersection take $L=1$. If $C\cap\{L\ge0\}$ is nonempty,
$|X|$ has positive minimum there. Replace $X$ by a large scalar
multiple, so that $q|X|^2>B L_+$ on this compact set. On the
remainder of $C$ the term $bL_-$ already ensures strict positivity
of $F$. At $x$ the upper bound $J$ is strictly negative. Take
a smaller common positive margin by compactness, then approximate
the coefficients by rationals uniformly on the simplex. Continuity
preserves strict margins after shrinking the bound once more. If
$C$ is empty only the negative inequality is needed.
\end{proof}

The possibility of using two different strict margins is important.
A test only just nonnegative on the desired set could change sign
under the higher order terms in the curvature formula. The lemma
also allows rational approximation when the slice is irrational.

\begin{lemma}[A set defined by one lower bound]\label{lem:one}
For any $X,L$ and real $h$, the set
\[
 C'=\{\lambda\in\Delta^d:F(X,L)(\lambda)\ge h\}
\]
satisfies \eqref{eq:slice}.
\end{lemma}

\begin{proof}
For $x\notin C'$ fix $X=X(x)$. These are at most $n$ equations.
On that slice $F$ is a strictly decreasing continuous piecewise
linear function of the single variable $L$, with image $\R$ when
viewed as a function on $\R$. Its superlevel set is given by an
affine upper bound on $L$, violated at $x$. The convex hull of
the good part therefore misses $x$.
\end{proof}

\subsection{Choosing tests for a graph}

Enumerate the countable set of all rational triples
$(X_j,L_j,\delta_j)$ with $\delta_j>0$. Write $F_j,J_j$ for the
two expressions \eqref{eq:F} and \eqref{eq:J}. Let $\Gamma$ be
a closed subset of $Z\times\Delta^d$ with fibres $C_t$ satisfying
the slice condition. Put
\[
 O_j=\{t:F_j>\delta_j\text{ on }C_t\}.
\]
The complement is the projection of the compact set of
$(t,\lambda)\in\Gamma$ for which $F_j(\lambda)\le\delta_j$.
It follows that $O_j$ is open. This argument uses upper control of
the fibres only. In particular an empty fibre belongs to every
$O_j$.

For each $j$ choose a smooth $u_j:Z\to[0,1]$ positive precisely on
$O_j$. To construct it choose countably many smooth nonnegative
bumps with supports in $O_j$ whose positivity sets cover $O_j$.
Use a finite atlas with relatively compact smaller charts covering
$Z$ to measure the $C^i$ norms. Scale the $i$th bump by a positive
number so its $C^i$ norm is at most $2^{-i}$. The sum converges
with all derivatives because for each order only finitely many
summands escape the bound. For the empty open set take zero. This
is the usual smooth zero-set construction \cite{Lee}.

The tests have the two properties
\begin{align}
 (t,\lambda)\in\Gamma,\ u_j(t)>0
 &\ \Longrightarrow\ F_j(\lambda)>\delta_j,\label{eq:all}\\
 (t,\lambda)\notin\Gamma
 &\ \Longrightarrow\
 \exists j\ \big[u_j(t)>0,\ J_j(\lambda)<-\delta_j\big].
 \label{eq:one}
\end{align}
The second follows by applying Lemma~\ref{lem:separate} at that
fibre. There is no selection of a smoothly varying plane through a
moving excluded point. The index $j$ witnessing exclusion is allowed
to change arbitrarily.

\section[Preparing the metric]{Preparing one metric for all the tests}\label{sec:prepare}

In this section assume $\alpha>1$, $D\ge\alpha^2$. Let
$\mathcal B$ be a ball as in Theorem~\ref{thm:fixed}. Choose
$y_0\in\mathcal B$ so that $z_0=|y_0|^{-k}$ is in the interval
$(z_b,1)$ of Lemma~\ref{lem:profile}. For $D>\alpha^2$ any point
of $\mathcal B$ works. Write $W_b(y)=w(|y|^{-k})$ for the resulting
smooth factor. We now modify it once, independently of the desired
graph.

\subsection{Reserves of positive scalar curvature}

There is a smaller open ball $\mathcal B_0$ about $y_0$ with
$\overline{\mathcal B_0}\subset\mathcal B$ on whose closure
$W_b$ is harmonic and the obstacle gap in \eqref{eq:radial} is
strictly positive. Choose a smooth radial function $0\le\zeta\le1$
equal to one on an annulus containing this closure, zero off a compact
subset of $z_b<r^{-k}<1$, with both transitions supported inside
the two annuli of strict positivity of $-\Delta_\delta W_b$ supplied
by the lemma. Shrink $\mathcal B_0$ if necessary. In particular
\[
 \min_{\supp d\zeta}(-\Delta_\delta W_b)>0.
\]

Choose open balls $B_j$ with disjoint closures compactly contained
in $\mathcal B_0$, accumulating only at an interior point outside
all the closures. For example choose a point $y_*$, a unit vector
$e$ and a small length $h>0$ such that
$\overline{B(y_*,2h)}\subset\mathcal B_0$. Take centres
$y_j=y_*+2^{-j}he$ and radii $h_j=2^{-j-3}h$, starting at $j=1$.
On each ball choose a smooth cutoff $0\le\psi_j\le1$ equal to one
for $|y-y_j|\le h_j/3$, strictly decreasing to zero for
$h_j/3<|y-y_j|<2h_j/3$ and zero beyond. The open region
$|y-y_j|<h_j/4$ will be called the core.

Choose a smooth nonnegative function $\chi_j$ compactly supported
in $B_j$ that vanishes on the core and is positive on
$\supp d\psi_j$. One can take a smooth annular bump positive between
radii $h_j/4$ and $3h_j/4$. Choose positive $c_j$ so that
\[
 \|c_j\chi_j\|_{C^{j+2}(\R^n)}\le\eps 2^{-j},\qquad
 \chi_{\rm loc}=\sum_{j\ge1}c_j\chi_j .
\]
We extend the summands by zero. The same derivative argument as
for $u_j$ gives smoothness on $\R^n$ including $y_*$. At $y_*$
all derivatives of the sum vanish. The sum is supported on a compact
subset of $\mathcal B_0$ and $\|\chi_{\rm loc}\|_{C^2}\le\eps$.

Put
\begin{equation}\label{eq:background}
 W=W_b+\zeta N\chi_{\rm loc}.
\end{equation}
There is no Kelvin extension in this potential. Its cutoff preserves
both end formulae. On every fixed compact set the potential has
$C^2$ norm at most $C\eps$. To see this directly, move the
derivatives onto the smooth compactly supported source in the
convolution. The kernel $|y|^{-k}$ is integrable on bounded sets
and the source support stays in a fixed ball. The same argument
gives smoothness in all orders.

\begin{lemma}\label{lem:reserved}
For sufficiently small $\eps>0$, $W$ has nonnegative source
$\chi=-\Delta_\delta W$. In $\mathcal B_0$ this source equals
$\chi_{\rm loc}$. The factor satisfies \eqref{eq:radial} with
precisely the equality spheres of $W_b$. Moreover $y\mapsto y/W(y)$
has invertible derivative throughout $\overline{\mathcal B_0}$.
\end{lemma}

\begin{proof}
The product rule gives
\[
 \chi=-\Delta_\delta W_b+\zeta\chi_{\rm loc}
   -2\nabla\zeta\cdot\nabla N\chi_{\rm loc}
   -(\Delta_\delta\zeta)N\chi_{\rm loc}.
\]
The last two terms are supported where the first has a positive
lower bound and are uniformly $O(\eps)$. On $\mathcal B_0$ the
first and last two terms vanish. Since $\zeta N\chi_{\rm loc}\ge0$
and is zero near each contact sphere, the inequality and exact
contacts persist.

For the radial background the differential of $y/W_b$ has
tangential eigenvalue $1/W_b$ and radial eigenvalue
$(W_b-r\partial_r W_b)/W_b^2$. Both are positive, using
$w'\ge\alpha$ and $\partial_r z<0$. Their minimum on the compact
ball is positive. The $C^1$ control in \eqref{eq:background}
therefore gives invertibility also for the new factor.
\end{proof}

Define $g_*=W^{4/k}\delta$ and $\rho_*=(W/U)^s$. The curvature
$R_*=c_nW^{-p}\chi$ is strictly positive on each
$\supp d\psi_j$ and zero on every core. There need not be a common
positive lower bound on the transition regions.

\subsection{Linear and quadratic functions in spatial coordinates}

For $\xi\in\R^n$ set
\[
 V_\xi(y)=\frac{\xi\cdot y}{W(y)},\qquad
 V_2(y)=\frac{|y|^2}{2nW(y)} .
\]
The label $2$ denotes the quadratic numerator. By
Lemma~\ref{lem:reserved}, there are constants $0<q\le Q$ and
$0<b\le B$ such that throughout $\overline{\mathcal B_0}$
\begin{equation}\label{eq:constants}
 q|\xi|^2\le\beta |dV_\xi|_*^2\le Q|\xi|^2,\qquad
 b\le 2 W^{-p}\le B.
\end{equation}
The derivative and norm are spatial and use $g_*$.
The first pair of inequalities follows by taking the extrema on
the product of the closed ball and the unit sphere of $\xi$.
The product identity \eqref{eq:prod} gives exactly
\begin{align}
 \Delta_*V_\xi&=W^{-p}\chi V_\xi,\label{eq:lin}\\
 \Delta_*V_2&=W^{-p}(1+\chi V_2).\label{eq:quad}
\end{align}
Thus where $\chi=0$ the linear numerator produces no Laplacian
term, while its first derivative controls all $n$ components of
$\xi$. The second numerator gives a prescribed sign and size for
a Laplacian term. The identities hold also where $\chi>0$, which
will avoid a uniform lower bound for $\chi$ at the edges of its
support.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[scale=.85]
\fill[vir!12] (0,0) circle (2.25);
\fill[white] (0,0) circle (.75);
\draw[ink] (0,0) circle (3);
\draw[vir,dashed] (0,0) circle (1);
\draw[vir,dashed] (0,0) circle (2);
\draw[ochre,thin] (0,0) circle (.75);
\fill[ink] (0,0) circle(1.5pt);
\draw[ink] (.15,.1)--(2.84,2.5)--(3.35,2.5)
 node[right] {\small $\psi_j=1,\ \chi=0$ on the core};
\draw[vir] (1.5,.1)--(3.35,.65)
 node[right] {\small $\chi>0$ on $\supp d\psi_j$};
\draw[ink] (2.61,-.45)--(3.35,-1.45)
 node[right] {\small $\psi_j=0$ near $\partial B_j$};
\end{tikzpicture}
\caption{A section through a local test ball. The shaded annulus
contains the whole cutoff transition between the dashed circles.
The positive source in this annulus may depend on the ball.}
\label{fig:local}
\end{figure}

There is an order of choices implicit in this construction. The
location, cutoff and source in every ball have already been chosen.
They determine $W$ and hence the constants in \eqref{eq:constants}.
Only now do we enumerate the rational tests of
Section~\ref{sec:slices}, assigning one to each ball. This keeps
the background independent of the graph to be realized.

\section[Local perturbations]{Realization by localized affine perturbations}\label{sec:perturb}

Fix the graph $\Gamma$ of Theorem~\ref{thm:family} in a case
corresponding to $\mathscr C_n$. Start with the tests
$X_j,L_j,\delta_j$ and activation functions $u_j$ for the constants
in \eqref{eq:constants}. Define the density
\begin{equation}\label{eq:density}
 \rho_\lambda(t,y)=\rho_*(y)h(t,\lambda,y)
\end{equation}
by the formula
\begin{align}
 h&=1+\sum_{j\ge1} h_j^{\rm pert},\label{eq:h}\\
 h_j^{\rm pert}
 &=\psi_j(y)\Big(\eta_j(t)V_{X_j(\lambda)}(y)
      +\eta_j(t)^2 L_j(\lambda)V_2(y)\Big),\label{eq:pert}\\
 \eta_j(t)&=\sigma_j u_j(t),\qquad \sigma_j>0.\nonumber
\end{align}
The constants $\sigma_j$ will be small, but strictly positive.
Every summand is affine in $\lambda$. In particular the squared
factor in the second term is a function of $t$ only. After choosing
these constants, evaluation at the vertices gives \eqref{eq:family}.

\subsection{Ensuring the common data}

For each $j$ choose an upper bound on $\sigma_j\le1$ so that
\begin{equation}\label{eq:smooth}
 \|h_j^{\rm pert}\|_{C^{j+2}(Z\times\Delta^d\times M)}
          \le \eps_1 2^{-j}
\end{equation}
for every smaller positive value. Here the simplex derivatives are
taken in affine coordinates on the ambient space, and finitely many
charts suffice for $Z$ and the compact spatial support. Each summand
is a linear combination of two fixed smooth functions with coefficients
$\sigma_j$ and $\sigma_j^2$. It suffices to bound the two terms
separately. As before the series of derivatives converges uniformly
at each order. In particular all derivatives of $h-1$ at the
accumulation point of the supports vanish. This ensures that the
curvature there is exactly that of the background.

Take $\eps_1$ small enough that $1/2\le h\le3/2$ everywhere.
The comparison factor for \eqref{eq:density} is $Wh^{1/s}$.
The strict obstacle gap on the compact support region in
$\mathcal B_0$ allows a further uniform smallness condition on
$\eps_1$ so that
\[
 Wh^{1/s}>2\alpha r^{-k/2}
       \quad\text{on }\overline{\mathcal B_0}.
\]
Off this ball the old comparison is unchanged. Therefore
Lemma~\ref{lem:radial} gives exactly the prescribed minimizing
enclosures for all parameters. The data and minimality follow from
the unchanged factor near one and at infinity. In particular the
integrability assertion at the end of Lemma~\ref{lem:empty} applies.

\subsection{The calculation with a constant cutoff}

Within $B_j$ write $\eta=\eta_j(t)$, $\xi=X_j(\lambda)$,
$l=L_j(\lambda)$. Assume first that $\psi_j$ is one on a
neighbourhood. Then
\[
 h=1+\eta V_\xi+\eta^2lV_2,\qquad
 \Delta_* h=W^{-p}\big(\chi(h-1)+\eta^2 l\big).
\]
The latter identity is exact by \eqref{eq:lin}--\eqref{eq:quad}.
Combining it with \eqref{eq:t} gives
\begin{align}
 \mathcal T_{g_*}(h)
 &=W^{-p}\chi\big(c_n h-2(h-1)\big)\nonumber\\
 &\quad+\eta^2
 \left(\beta\frac{|dV_\xi+\eta l\,dV_2|_*^2}{h}
                     -2W^{-p}l\right).\label{eq:mainlocal}
\end{align}
The first term is nonnegative, since $c_n>2$ and $h>0$.
The second term at the centre of the core will decide the sign
when a test excludes a parameter.

By compactness there is a finite constant $C_j$ such that
\begin{equation}\label{eq:error}
 \left|\beta\frac{|dV_\xi+\eta l\,dV_2|_*^2}{h}
       -\beta |dV_\xi|_*^2\right|\le C_j\eta .
\end{equation}
For example use $|1/h-1|\le2|h-1|$ and
$|h-1|\le\eta(|V_\xi|+|l V_2|)$ when $\eta\le1$, and expand
the square. The suprema of these fixed functions and derivatives
on the ball and the simplex suffice. No division by $u_j$ or
lower bound on its positive values enters this estimate. Shrink
the allowed $\sigma_j$ until $C_j\sigma_j<\delta_j/2$.

By \eqref{eq:constants} the quantity
$\beta |dV_\xi|_*^2-2W^{-p}l$ lies between
$F_j(\lambda)$ and $J_j(\lambda)$. Thus at a parameter in $\Gamma$
with $u_j(t)>0$ the bracket in \eqref{eq:mainlocal} is at least
$\delta_j/2$. If $J_j(\lambda)<-\delta_j$ and $u_j(t)>0$, the
bracket is instead strictly less than $-\delta_j/2$. The first
term vanishes on the core, so this second case gives a strictly
negative value there, however small $\eta>0$ is.

\subsection{The transition and the complement}

On $\supp d\psi_j$ we have a positive minimum of $R_*$ depending
on $j$. The map from the values and first two derivatives of $h$
to $\mathcal T_{g_*}(h)$ is smooth for $h>0$. Therefore on this
compact set
\[
 |\mathcal T_{g_*}(h)-R_*|\le C'_j\sigma_j
\]
uniformly over $t,\lambda$, for a finite $C'_j$. Reduce the bound
on $\sigma_j$ to make the right side less than half the minimum
of $R_*$. The complement of $\supp d\psi_j$ in $B_j$ consists
only of regions on which $\psi_j$ is identically one or zero nearby.
In the latter case $h=1$. If $u_j(t)=0$ then $h=1$ on the entire
ball at that $t$. All these tests involve spatial derivatives only.

We may now choose a strictly positive $\sigma_j$ below each of the
finitely many bounds for that index. The summability conditions
remain valid. There are no interactions between different tests at
the level of $\mathcal T_{g_*}$, since the supports are disjoint
and the background metric is fixed.

\begin{proposition}\label{prop:realization}
With the preceding choices the graph of admissible parameters of
\eqref{eq:density} is precisely $\Gamma$.
\end{proposition}

\begin{proof}
For a pair in $\Gamma$, \eqref{eq:all} and the estimates just
proved give nonnegative $\mathcal T_{g_*}(h)$ in every ball. Off the
balls it equals $R_*\ge0$, including at the accumulation point.
For an excluded pair use \eqref{eq:one} and the core calculation to
obtain strict negativity. The sign of $\mathcal T_{g_*}(h)$ is the
sign of the scalar curvature of $h^{2/(n-1)}g_*$, which is also the
sign of $S_f$ for the original density by \eqref{eq:transform}.
All other conditions were verified before the sign tests.
\end{proof}

The same proof permits any finite collection of additional uniform
smallness constraints on the derivatives of $\rho_\lambda-\rho_*$
in the product variables. Indeed one can increase the order $j+2$
in \eqref{eq:smooth} by a fixed integer and decrease $\eps_1$.
This is useful because it separates the topology of the exact good
set from the size of the variation of the density.

\section[Assembly]{The affine case and assembly of the classification}\label{sec:assembly}

\subsection{Unit density as the only admissible value}

At $(\alpha,D)=(1,1)$, Lemma~\ref{lem:representation} already
shows that only the unit density can be admissible. It is admissible
even with strict outer minimization. Indeed
\[
 U-2r^{-k/2}=(1-r^{-k/2})^2
\]
and the equality set consists precisely of the unit sphere.
At arbitrary scale and strict equality in the Penrose inequality,
Corollary~\ref{cor:rigidity} gives the same restriction. Thus whenever
these unit data are required, the equation for the admissible graph
is the simultaneous system
\begin{equation}\label{eq:infaffine}
 \sum_{i=0}^d\lambda_i(\rho_i(t,y)-1)=0
                      \quad\text{for all }y\in M .
\end{equation}
For fixed $t$ these are affine equations on the simplex.

\begin{proposition}[Smooth matrix representation]\label{prop:kernel}
The graphs given by \eqref{eq:infaffine} for smooth normalized
families at the unit data are exactly the graphs in
\eqref{eq:kernel}, with either convention of outer minimization.
\end{proposition}

\begin{proof}
Choose a countable dense set $y_j$ in $M$ and let
$v_j(t)$ be the column with entries $\rho_i(t,y_j)-1$.
Choose positive constants $c_j$ small enough that
$\|c_j v_jv_j^{\mathsf T}\|_{C^j(Z)}\le2^{-j}$. The matrix
\[
 G(t)=\sum_j c_j v_j(t)v_j(t)^{\mathsf T}
\]
is smooth and positive semidefinite. Its kernel is the intersection
of the kernels of all $v_j(t)^{\mathsf T}$, by evaluating the
nonnegative quadratic form term by term. Continuity in $y$ then
gives \eqref{eq:infaffine}.

Conversely let $G$ be as in \eqref{eq:kernel}. Choose $d+1$
linearly independent smooth real functions $\phi_i$ compactly
supported in the prescribed ball, for example nonzero bumps on
disjoint smaller balls. Define
\[
 \rho_\lambda(t,y)
  =1+\eps\sum_{i=0}^d (G(t)\lambda)_i\phi_i(y).
\]
This is affine in $\lambda$. Compactness bounds the sum uniformly.
For small enough $\eps>0$ we have a positive density. The factor
$U\rho_\lambda^{1/s}$ retains the strict radial obstacle inequality
on the compact perturbation region, and elsewhere it is $U$.
The boundary and end data are unchanged. By linear independence
the density is one precisely for $G(t)\lambda=0$. This gives the
graph without taking a possibly nonsmooth square root of $G$.
\end{proof}

For one fibre, any affine section can be written as $D_0\lambda=0$
by using $\sum_i\lambda_i=1$ to homogenize constants. Take
$G=D_0^{\mathsf T}D_0$. This includes the full simplex when
$D_0=0$, and the empty set when $G$ is the identity.

\subsection{A closed graph of affine sections which is impossible}

Let $\Delta^2$ have coordinates $x,y\ge0$, $x+y\le1$. On the
circle take $s_0(t)=(1-\cos t)/8$. At parameters with $s_0(t)>0$
use the line section
\begin{equation}\label{eq:badgraph}
 y=s_0(t)^2-s_0(t)x .
\end{equation}
At the unique zero use the singleton $(0,0)$. These fibres form
a closed graph because the two endpoints for $s_0>0$ are
$(0,s_0^2)$ and $(s_0,0)$.

Suppose a continuous family of affine equations described the graph.
Each row, say $A(t)x+B(t)y+C(t)=0$, would satisfy
\[
 C(t)=-B(t)s_0(t)^2,\qquad A(t)=B(t)s_0(t)
\]
when $s_0(t)>0$. Taking limits shows that each equation vanishes on
the entire edge $y=0$ at $s_0=0$. This contradicts the prescribed
singleton, so no smooth matrix family \eqref{eq:kernel} works.
The obstruction is the limiting direction of the lines, which is
invisible in the limiting set of points alone.

On the other hand this graph does occur in the first row of
Theorem~\ref{thm:fixed} and the weak case of its second row,
since $2\le n$ and the graph is closed. This example distinguishes
the two simultaneous statements using a single auxiliary circle.

\subsection{Completion of the proofs}

\begin{proof}[Proof of Theorems~\ref{thm:fixed} and \ref{thm:family}
at fixed scale]
If there is an admissible parameter, the positive representation forces
either the unit density with $(\alpha,D)=(1,1)$ or $\alpha>1$.
The inequality of Proposition~\ref{prop:comparison} forces
$D\ge\alpha^2$. In the strict case equality forces the unit density
by Corollary~\ref{cor:rigidity}. These alternatives exclude every
other case. Lemma~\ref{lem:empty} realizes the empty graph by taking
all densities identical, independent of $t$.

The unit case is Proposition~\ref{prop:kernel}. In the remaining
cases the necessity of the slice condition and graph closedness
follows from Proposition~\ref{prop:slice}. Take the radial factor of
Lemma~\ref{lem:profile}, apply the modification of
Lemma~\ref{lem:reserved}, then use Proposition~\ref{prop:realization}.
This gives the prescribed graph. The unchanged equality sets in
Lemma~\ref{lem:radial} give the claimed number of minimizers.
Rescaling restores the data in \eqref{eq:units}. For one fibre take
$Z$ to be a point.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:free} and \ref{thm:family}
with choice of scale]
Choose the equivalent parameters
\[
 \ell=\left(\frac{A}{\omega(2\alpha)^s}\right)^{1/(n-1)},
 \qquad D=\frac{m}{P(A)}\alpha^2.
\]
Above the bound take any $\alpha>1$. At weak equality choose
$\alpha>1$ large enough that the prescribed ball meets
$1<r<\alpha^{2/k}$. For strict equality take $\alpha=1$.
Below the bound one can also take $\alpha=1$. The fixed-scale
theorems give all the stated realizations. Conversely as $\alpha$
varies no further cases arise, since the affine class lies in
the slice class and graphs \eqref{eq:kernel} are closed with
affine fibres.

The profile of Section~\ref{sec:prepare} was fixed before the
parameters, and $\rho_*=1$ works for the affine case. For the
empty graph alone one may choose the density of
Lemma~\ref{lem:empty}. Thus the common-profile assertion holds
in each case.
\end{proof}

\subsection{A quantitative distinction near the reference metric}

A small change of density in the unweighted $C^2$ norm can
carry a large change of mass, since the mass sees a coefficient
rather than the pointwise size on the end. We give a refinement
for the regime of strict numerical inequality. It complements
the fixed-data radial construction, which may involve large
changes from the reference factor.

\begin{proposition}\label{prop:small}
When $m>P(A)$ and the scale is free, the realizations of
Theorem~\ref{thm:family} can be chosen with all densities arbitrarily
close to one in the unweighted spatial $C^2$ norm in $y$ coordinates,
uniformly over the parameters. Their variation is still supported
in the prescribed ball and the horizon is strictly outer minimizing.
\end{proposition}

\begin{proof}
We modify the preparation of the background. Choose the test balls
and local source $\chi_{\rm loc}$ as in Section~\ref{sec:prepare}
inside the prescribed ball, before choosing $W$. Use the potential
$N\widetilde\chi_{\rm loc}$ of the Kelvin extension this time.
Its $C^2$ norm in the exterior can be made as small as desired,
as can its $r$-weighted first derivatives. For the bounded part
use the convolution estimate of Section~\ref{sec:prepare} and the
fact that the support and its inverse lie in a fixed annulus.
For the unbounded part differentiate the kernel at distance
comparable to $r$ from the support.

Let $\chi_R$ be a nonnegative smooth radial source in $R<r<2R$
for $R$ far beyond the ball. Normalize its Kelvin extension so
that $\int\widetilde\chi_R=k\omega$. A fixed radial bump at scale
$R$ multiplied by a constant of order $R^{-n}$ suffices by
\eqref{eq:integral}. Put $v_R=N\widetilde\chi_R$. On $r\ge1$
we have
\begin{equation}\label{eq:shell}
 |v_R|+r|v_R'|+r^2|v_R''|\le C R^{-k}.
\end{equation}
Indeed the total inverted source is $O(R^{-k})$ by
\eqref{eq:integral}. The formula
\[
 -v_R'(r)=\frac1{\omega r^{n-1}}
                  \int_{|y|<r}\widetilde\chi_R(y)\dd y
\]
gives the derivative estimate separately for $r<R$ and $r\ge R$.
Integrate towards infinity on the two regions for the value bound,
and use the radial equation with $\chi_R=O(R^{-n})$ on its
support for the second derivative.

Consider
\[
 W_T=U+N\widetilde\chi_{\rm loc}+T v_R,
               \qquad 0\le T\le T_0.
\]
The mass at unit scale is $2(1+\gamma+T)$ with
$\gamma=\int\widetilde\chi_{\rm loc}/(k\omega)$. The area at
$T=0$ tends to $\omega 2^s$ as the local source decreases to zero,
and the mass tends to two. Fix $T_0>m/P(A)-1$. For a sufficiently
small positive local source the mass divided by $P$ of the actual
area at zero is less than $m/P(A)$. At $T_0$ it is greater for
that sufficiently small source and all sufficiently large $R$,
by \eqref{eq:shell}. By continuity a value of $T$ gives the required
ratio. Rescale $\ell$ using the actual area at this value of $T$.
This fixes $m$ and $A$ exactly.

We verify outer minimization, since the new boundary density need
not be constant in the angular variable. Write
$\rho_*=(W_T/U)^s$. Its normal derivative vanishes at one by
Kelvin symmetry. The reference radial area factor
$D_0(r)=r^{n-1}U^s$ satisfies
\[
 r(\log D_0)'=(n-1)\frac{1-r^{-k}}{1+r^{-k}} .
\]
This is bounded below by a positive constant times $r-1$ on
$1\le r\le2$ and by a positive constant on $r\ge2$. The term
$r\partial_r\log\rho_*$ is arbitrarily small in absolute value,
and on the first interval it is bounded by an arbitrarily small
constant times $r-1$ by the second derivative estimate. Therefore
$D_0(r)\rho_*(r,\theta)$ increases strictly along each ray for
$r>1$. Equivalently the field
\[
 Y=D_0(1)\rho_*(1,\theta)r^{1-n} e_r
\]
is divergence free for $r>0$ with norm at most $W_T^s$ on $M$,
strictly less off the unit sphere. Its flux is the weighted area
at the boundary. The proof of Lemma~\ref{lem:radial} gives uniqueness.

Finally $y/W_T$ has invertible derivative on the chosen ball by
$C^1$ closeness to $y/U$. The source equals $\chi_{\rm loc}$
there. The proof of Proposition~\ref{prop:realization} now applies
with this $W_T$. The new calibration inequality has a strict gap
on the compact support and all perturbations can be chosen as small
as required in $C^2$. The facts about decay follow as before from
harmonicity of the factors sufficiently far out. This proves the
proposition.
\end{proof}

\section[Probability mixtures]{Probability mixtures on a compact manifold}\label{sec:prob}

Let $Y$ be a nonempty compact smooth manifold, possibly a finite
set. Write $\PP(Y)$ for the probability measures with the topology
of weak convergence against continuous real functions. This is a
compact metrizable convex set in the dual of $C(Y)$ with its
weak-star topology \cite{Rudin}. For continuous $\phi$ use
$\langle\phi,\mu\rangle=\int_Y\phi\dd\mu$. A family now takes
the form
\begin{equation}\label{eq:probfamily}
 \rho_\mu(t,y)=\int_Y r_0(t,u,y)\dd\mu(u),\qquad
              \mu\in\PP(Y),
\end{equation}
where $r_0$ is smooth and positive on $Z\times Y\times M$.
As before we impose the data, decay and horizon requirements for
every mixture. In the constructions there will be a common profile
outside the prescribed ball, independent of both $t$ and $u$.
A simplex of weights is the special case of a finite $Y$ with one
point per vertex.

\subsection{The moment condition}

For a compact $C\subseteq\PP(Y)$ and a probability $\mu\notin C$,
we ask for $n$ continuous real functions $\phi_1,\dots,\phi_n$
on $Y$, allowing repetitions or zeros, such that
\begin{align}
 L_\mu&=\{\nu\in\PP(Y):
    \langle\phi_i,\nu\rangle=\langle\phi_i,\mu\rangle\ (1\le i\le n)\},
        \label{eq:mom}\\
 \mu&\notin\cconv(C\cap L_\mu).\label{eq:slicemeasures}
\end{align}
The bar denotes weak closure. We call this the moment condition
when it holds at every $\mu\notin C$. In the finite case affine
functions on the simplex are integrals of their vertex values,
so \eqref{eq:slicemeasures} is exactly \eqref{eq:slice}.

\begin{theorem}[Classification for probability laws]\label{thm:prob}
Theorems~\ref{thm:free} and \ref{thm:fixed} extend to
\eqref{eq:probfamily} with the following simultaneous interpretations.
\begin{enumerate}
 \item In the cases $\mathscr C_n$ the possible graphs are exactly
 the closed subsets of $Z\times\PP(Y)$ with each fibre satisfying
 the moment condition.
 \item In the cases $\mathscr A$ they are the graphs of equations
 \begin{equation}\label{eq:integralkernel}
   \int_Y G(t,u,v)\dd\mu(v)=0\qquad\text{for every }u\in Y ,
 \end{equation}
 for smooth real symmetric positive semidefinite kernels $G$ on
 $Z\times Y\times Y$. Positive semidefiniteness means that every
 finite evaluation matrix at each $t$ is positive semidefinite.
 \item In the remaining cases only the empty graph occurs.
\end{enumerate}
The same choices of scale and the same localization statements work.
In particular the spatial background for the first case can be
chosen independently of the compact manifolds $Y$ and $Z$.
\end{theorem}

\begin{proof}[Necessity in the first case]
For each spatial point, derivatives of $r_0$ through order two
can be integrated against $\mu$ to obtain those of the mixture.
The resulting functions of $(t,\mu)$ are continuous by compactness
of $Y$ and uniform continuity on compact spatial sets. Therefore
the curvature graph is closed. At a failed point choose $y$ with
negative curvature expression and freeze the logarithmic gradient
as in \eqref{eq:gradient-slice}. Each of the $n$ components of
that equation now imposes one moment. On their common level set
the curvature expression reduces to a continuous affine function
of the law. Its nonnegative set contains the closed convex hull of
the good laws in that level and omits the failed law.
\end{proof}

\begin{proof}[Sufficiency in the first case]
We give the details needed to transfer the two-margin lemma to this
space. Write $L_\mu$ as the zero set of a vector of moments
$X(\nu)=\langle\xi,\nu\rangle$, subtracting the prescribed values
from the functions to absorb constants. Strict separation of
$\mu$ from the weakly closed convex hull in
\eqref{eq:slicemeasures} gives a scalar moment
$L(\nu)=\langle l,\nu\rangle$ positive at $\mu$ and negative on
$C\cap L_\mu$ unless the latter is empty, when we may take $l=1$.
Here we use separation in the locally convex space of finite signed
measures paired with $C(Y)$ \cite{Rudin}. Its weak-star continuous
linear functionals are precisely the evaluations at continuous
functions, and the affine constant is absorbed using total mass one.

As in Lemma~\ref{lem:separate}, scaling $\xi$ gives strict margins
in \eqref{eq:margin}. There is a countable collection of smooth real
functions uniformly dense in $C(Y)$. For example $C(Y)$ is separable
by compact metrizability, and smooth functions are uniformly dense
by local approximation and a smooth partition of unity
\cite{Lee}. Approximate each member of a countable dense set to
successive accuracies. Uniform approximation on $Y$ gives uniform
approximation of the moments over all probability laws. Thus a
countable list of smooth $(\xi_j,l_j)$ and positive rational
$\delta_j$ suffices to realize the margins at all excluded points.
In particular one gets the same class if \eqref{eq:mom} requires
smooth test functions. To see this last assertion explicitly, for
a separating pair $X,L$ after approximation, fix $X$ at its new
value at $\mu$ and apply the argument of Lemma~\ref{lem:one}.

Use these triples in the graph argument of
Section~\ref{sec:slices}, replacing the simplex by $\PP(Y)$.
Compactness again makes the activation sets open. The formula
for the kernel $r_0$ is obtained by taking $X_j=\xi_j(u)$ and
$L_j=l_j(u)$ in \eqref{eq:pert} and multiplying $h$ by $\rho_*$.
For \eqref{eq:smooth} use derivatives on $Z\times Y\times M$.
The resulting kernel is smooth, positive, and integrates to the
original perturbation formula with the two moments. The constants
in the uniform error estimates use only bounded values of these
moments for each $j$, which follow from compactness of $Y$.
Thus every sign and every horizon estimate carries over. This
proves exact realization.
\end{proof}

\begin{proof}[The kernel case and the empty case]
For the kernel case the good laws are exactly those whose density
is identically one. Using again a dense sequence $y_j$ of spatial
points, define $b_j(t,u)=r_0(t,u,y_j)-1$ and
\[
 G(t,u,v)=\sum_j c_j b_j(t,u)b_j(t,v)
\]
with positive constants giving summable bounds for all derivatives
as in Proposition~\ref{prop:kernel}. This kernel has the stipulated
positivity. Equation~\eqref{eq:integralkernel} implies, by integrating
again against $\mu$,
\[
 \sum_j c_j\Big(\int_Y b_j(t,u)\dd\mu(u)\Big)^2=0.
\]
Consequently every summand vanishes and the mixture equals one on
the dense set, hence everywhere. The converse follows term by term.

Given any smooth kernel as in the theorem, take a dense sequence
$u_j$ in $Y$ and nonzero smooth bumps $\phi_j$ on disjoint spatial
balls accumulating inside the prescribed ball. Define
\[
 r_0(t,v,y)=1+\sum_j e_j G(t,u_j,v)\phi_j(y).
\]
Choose $e_j>0$ with summable increasing-order derivative bounds
and with the whole sum sufficiently small in uniform norm.
This preserves the unit-data calibration, as in the finite case.
After integration against $\mu$ the density is one exactly when
each coefficient vanishes, by the disjoint supports. By continuity
these equations are equivalent to \eqref{eq:integralkernel}.
In the empty case take a constant kernel in the variables $t,v$
using Lemma~\ref{lem:empty}. The exclusions of all other possibilities
are pointwise in the density, as before.
\end{proof}

\subsection{An application to probability laws of zero variance}

Let $H$ be any closed subset of $Y$. Consider
\[
 C_H=\{\delta_u:u\in H\}.
\]
We show that precisely these Dirac laws can be the admissible laws
of \eqref{eq:probfamily} in the cases $\mathscr C_n$. The example
is useful even with $H=Y$, because then every pure law passes but
every nontrivial mixture fails.

A probability law $\mu$ which is not a Dirac mass has a continuous
function $v$ of positive variance, for example one taking distinct
values near two different support points. Restrict to the single
level $\int v\dd\nu=\int v\dd\mu=b$. The affine functional
$\int v^2\dd\nu-b^2$ vanishes on every Dirac mass in that level
and is positive at $\mu$. Thus \eqref{eq:slicemeasures} holds there.
If instead $\mu=\delta_u$ for $u\notin H$, a continuous function
vanishing on $H$ and taking value one at $u$ suffices with no level
equations. The set $C_H$ is compact, so Theorem~\ref{thm:prob}
applies. For any closed $H'\subseteq Z\times Y$ the same proof
gives the entire graph $\{(t,\delta_u):(t,u)\in H'\}$.

In the strict equality problem every admissible fibre is convex,
by \eqref{eq:integralkernel}. Thus two good Dirac laws there force
the entire segment, in contrast to this example. This comparison is
independent of the dimension or topology of the index manifold.

\section[Testing sets]{Exactly which parameters must be tested?}\label{sec:testing}

Throughout this section the data correspond to one of the cases
$\mathscr C_n$, unless otherwise indicated. Use either
$K_0=\Delta^d$ or $K_0=\PP(Y)$. For $E\subseteq K_0$ write
$\overline E$ for its closure. We say that $E$ \emph{forces} $x$
if every family with the prescribed data and horizon conditions
which is admissible on $E$ is also admissible at $x$.

\subsection{The forcing hull}

\begin{theorem}\label{thm:hull}
The points forced by $E$ form precisely the set
\begin{equation}\label{eq:forced}
 \HHull(E)=
 \{x\in K_0:\ x\in\cconv(\overline E\cap L)
                       \text{ for every allowed }L\ni x\}.
\end{equation}
For the simplex, $L$ runs through affine subspaces of codimension at
most $n$. For probability laws, $L$ runs through levels of $n$
continuous moments as in \eqref{eq:mom}. In particular $\HHull(E)$
is itself an admissible locus with the prescribed data.
\end{theorem}

\begin{proof}
Every admissible locus $C$ containing $E$ contains $\overline E$.
If $x\notin C$, the necessary slice condition gives a level on
which the closed convex hull of $C\cap L$ misses $x$. This proves
sufficiency of the test in \eqref{eq:forced}.

Conversely suppose a level witnesses failure of \eqref{eq:forced}.
Use the two-margin construction with $C=\overline E$ and this
point. We do not need any slice assumption at the other points.
The set $\{F\ge\delta_0\}$ contains $\overline E$ and excludes
$x$ since $F\le J$. This closed set meets the required condition
at every point outside it by Lemma~\ref{lem:one}, or the same
proof fixing the vector of moments. The realization theorem now
gives a family admissible on $E$ and failing at $x$.

Finally any intersection of closed sets satisfying the slice or
moment condition again satisfies it. For a point outside the
intersection choose a member missing it and use that member's
level. Thus the intersection of all the loci containing $E$ is
an admissible locus. It equals the set of forced points.
\end{proof}

In the finite-dimensional affine case $\mathscr A$ the corresponding
answer is $\aff(E)\cap\Delta^d$, with empty hull for empty $E$.
Indeed all loci are affine sections and the affine hull itself gives
an attainable section. In particular the vertices alone suffice
in the affine case. The next result quantifies the difference from
$\mathscr C_n$.

\subsection{The support threshold}

Write $\PP_j(Y)$ for laws with support size at most $j$. It is
compact since it is the image of $\Delta^{j-1}\times Y^j$ by
$(\lambda,u)\mapsto\sum_i\lambda_i\delta_{u_i}$. We recall the
part of the theory of extreme moment measures needed below
\cite{Winkler,Pinelis}.

\begin{lemma}\label{lem:moment-extreme}
Every extreme point of a nonempty level of $n$ continuous moments
in $\PP(Y)$ is supported on at most $n+1$ points.
\end{lemma}

\begin{proof}
Suppose $\nu$ has at least $n+2$ support points. Choose $n+2$
disjoint Borel neighbourhoods $U_j$ of these points, each of positive
measure. The vectors
\[
 \left(\nu(U_j),\ \int_{U_j}\phi_1\dd\nu,\ldots,
                         \int_{U_j}\phi_n\dd\nu\right)\in\R^{n+1}
\]
are linearly dependent. For a nontrivial dependence with coefficients
$c_j$, put $h=\sum_j c_j\mathbf1_{U_j}$. After scaling we have
$|h|\le1$ and $h$ is nonzero on a set of positive measure.
The two measures $(1+h)\nu$ and $(1-h)\nu$ are distinct laws on
the same moment level as $\nu$ and average to $\nu$. Hence $\nu$
is not extreme.
\end{proof}

\begin{theorem}[Sharp universal tests]\label{thm:test}
In the probability case $E$ forces all laws if and only if
\begin{equation}\label{eq:small}
 \PP_{n+1}(Y)\subseteq\overline E .
\end{equation}
In a simplex $E$ forces all weights if and only if its closure
contains the entire $\min(n,d)$-skeleton, the union of the faces
of dimension at most $\min(n,d)$.
\end{theorem}

\begin{proof}
On any moment level, all extreme points belong to $\overline E$
under \eqref{eq:small} by Lemma~\ref{lem:moment-extreme}. The
level is compact and convex, so it is the closed convex hull of
its extreme points by Krein--Milman \cite{Rudin}. Every point
therefore passes \eqref{eq:forced}.

For the converse let
$\mu=\sum_{i=1}^h a_i\delta_{u_i}\notin\overline E$ with
$h\le n+1$, distinct $u_i$ and positive $a_i$. Choose $h-1$
continuous functions taking the values $\delta_{ij}$ at $u_j$,
one for each $1\le i<h$. Fix their moments at $a_i$ and complete
by zero functions up to $n$. On this level $\mu$ is the unique
measure supported on $\{u_1,\ldots,u_h\}$. Take any continuous
nonnegative function $l$ vanishing precisely on that finite set,
for instance the distance to the set for a compatible metric on
$Y$. Its integral has unique minimum zero at $\mu$ within the
level. The compact intersection of that level with $\overline E$
either is empty or has strictly positive minimum. This proves
failure of \eqref{eq:forced} for $\mu$.

For a finite space of size $d+1$, support on at most $n+1$ points
means exactly membership in the stated skeleton. Equivalently,
in a slice of a simplex a point with more positive coordinates
has a nonzero perturbation in both directions preserving all
$n$ equations and the sum. This is the finite version of
Lemma~\ref{lem:moment-extreme}.
\end{proof}

In particular, if $Y$ contains at least $n+1$ points, set
$E=\PP_n(Y)$ and choose a law with $n+1$ distinct atoms of
positive weight. The proof supplies a single closed separating
locus containing all of $E$ but missing that law. All mixtures on
at most $n$ atoms, including all pure densities, pass this test.
The numerical data of the failed law agree exactly with theirs.

\subsection{A sharp size threshold in finite dimensions}

For the simplex with $d>n$ the support threshold can be complemented
by a dimension bound for forcing just one extra point. Hausdorff
measure here is in the affine hull with its Euclidean metric.

\begin{proposition}\label{prop:haus}
If $\HH^n(\overline E)=0$ then $\HHull(E)=\overline E$.
For each interior $x$ there is a compact $E$ of finite positive
$\HH^n$ measure missing $x$ but forcing it. In this example no
finite subset of $E$ forces $x$.
\end{proposition}

\begin{proof}
If $\overline E$ is empty the first claim is immediate. Otherwise
fix $x\notin\overline E$ and let $\tau=\dist(x,\overline E)>0$.
Choose a uniformly rotated $(d-n)$-plane through $x$. For a ball
of radius $h<\tau/2$ centred at $u\in\overline E$, the probability
of meeting the ball is at most $C_{d,n}(h/\tau)^n$. Indeed the
distance of $u$ to this plane has the distribution of $|u-x|$
times the norm of the first $n$ coordinates of a uniform unit vector
in $\R^d$. The coordinate density on the unit $n$-ball is a constant
times
\[
 (1-|v|^2)^{(d-n-2)/2}.
\]
This follows by parameterizing the sphere by
$(v,\sqrt{1-|v|^2}\,\theta)$ with
$\theta\in\Sphere^{d-n-1}$. The surface factor from $\theta$ is
$(1-|v|^2)^{(d-n-1)/2}$ and the factor from $v$ is
$(1-|v|^2)^{-1/2}$. The density is bounded on $|v|\le1/2$ also
when $d=n+1$.

Cover $\overline E$ by countably many balls centred there with
radii less than $\tau/2$ and arbitrarily small sum of $n$th powers
of the radii, using the zero Hausdorff measure hypothesis
\cite{Mattila}. By the union bound some plane misses all the
balls. Thus $x$ fails \eqref{eq:forced}. The reverse inclusion
follows directly from the definition.

For the second assertion take a small $n$-sphere centred at $x$
in an affine $(n+1)$-plane and contained in the simplex. Every
allowed slice through $x$ meets this plane in dimension at least
one. It contains an antipodal pair of the sphere, whose midpoint
is $x$. Apply \eqref{eq:forced}. The assertion for finite subsets
follows from the first part.
\end{proof}

It matters that the hypothesis is on the closure. A countable
dense set on the sphere forces the same centre. The slice criterion
also shows that the full closed ball in its $(n+1)$-plane is forced
by that sphere. Through any point inside the ball take the line in
a given slice and use the two endpoints of its chord. No point
outside the ball is forced because that ball itself is a closed convex
locus.

\section[Quantitative tests]{Worst curvature and the accuracy of finite tests}\label{sec:quant}

The support bound also has a quantitative interpretation. In this
section we use the curvature $S_f$ in the fixed background, so that
all densities are measured in the same spatial units.

\begin{theorem}[Reduction of the minimum]\label{thm:worst}
Fix a spatial point $y$ and a mixture family on $Y$ as in
\eqref{eq:probfamily}. For fixed $t$ one has
\[
 \min_{\mu\in\PP(Y)} S_{-\log\rho_\mu}(y)
 =\min_{\mu\in\PP_{n+1}(Y)} S_{-\log\rho_\mu}(y).
\]
The same identity holds for the maximum. It holds for any fixed
$n$-dimensional Riemannian background, with no data assumptions
beyond positivity and the stated smooth mixture structure.
\end{theorem}

\begin{proof}
Take a minimizing law by compactness. Fix its logarithmic gradient
$b$ by the $n$ moment equations of \eqref{eq:gradient-slice}.
On the resulting compact convex level the value of the curvature is
\[
 R_g(y)+\beta |b|_g^2
                 -2\frac{\Delta_g\rho_\nu(y)}{\rho_\nu(y)} .
\]
Write the attained minimum as $c$. Multiplication of the inequality
$S_{-\log\rho_\nu}(y)\ge c$ by the positive denominator gives a
nonnegative continuous affine functional on the level. The zero
set is a nonempty compact face. It has an extreme point, which
is extreme in the whole level since the set is a face. The support
bound follows from Lemma~\ref{lem:moment-extreme}. For the maximum
reverse the inequality and use the same argument.
\end{proof}

Infimizing further in $y$ gives the equality of the global infima,
even if they are not attained on the exterior. In particular the
restriction to small supports loses no information about the worst
negative value. For a fixed simplex we next estimate the error of
finite sampling.

\subsection{An upper bound from a face grid}

Let $h=\min(n,d)$ and take $N\ge1$. Let $\mathcal G_N$ consist
of weights with at most $h+1$ positive coordinates all of which are
multiples of $1/N$. Its size is
\[
 \sum_{j=1}^{h+1}\binom{d+1}{j}\binom{N-1}{j-1}
       =O_{d,n}(N^h).
\]
Here a binomial coefficient is zero if the lower index exceeds the
nonnegative upper index. Suppose the densities satisfy the uniform
bounds
\begin{equation}\label{eq:jet}
 0<c\le\rho_i\le C,\qquad |d\rho_i|_g\le C,\qquad
 |\Delta_g\rho_i|\le C .
\end{equation}
For a single finite family satisfying \eqref{eq:decay} these hold
for suitable constants by compactness on bounded regions and the
end estimates. The point of specifying them is uniformity over
families.

\begin{proposition}\label{prop:grid}
There is a constant $K_1$ depending only on $c,C,n,d$ such that
for every spatial point $y$
\[
 0\le \min_{\lambda\in\mathcal G_N} S_{-\log\rho_\lambda}(y)
       -\min_{\lambda\in\Delta^d} S_{-\log\rho_\lambda}(y)
     \le K_1 N^{-2}.
\]
\end{proposition}

\begin{proof}
For a given $y$ choose a minimizing $\lambda$ supported on at most
$h+1$ coordinates by Theorem~\ref{thm:worst}. It lies in the
relative interior of the face spanned by its positive coordinates.
Choose a grid point $\lambda'$ in that face at $\ell^1$ distance
at most $(h+1)/N$. Indeed floor each $N\lambda_i$ and add one to
as many of the rounded entries as are needed to restore the sum,
choosing among those with positive fractional part. If the point
is already a vertex take $\lambda'=\lambda$.

In the direction $\lambda'-\lambda$ the first derivative at $\lambda$
is zero, since both small signs of the direction are feasible in the
face. To bound the second derivative use \eqref{eq:transform}. The
variable part has the form
\[
 (u,v,w)\longmapsto -2w/u+\beta |v|^2/u^2 ,
\]
in an orthonormal frame, with the three entries affine in $\lambda$.
The Hessian is bounded on the compact region specified by
\eqref{eq:jet}. The norm of the derivative of the triple along the
segment parametrized by $[0,1]$ is at most
$\sqrt{3}\,C\|\lambda'-\lambda\|_1$. Taylor's formula with integral
remainder gives the claim.
\end{proof}

\subsection{The exponent cannot be improved by choosing different points}

We show sharpness even if the test points are allowed to be
arbitrary weights, including weights of large support. In the next
result fix the numerical data in a case of Theorem~\ref{thm:fixed}
with class $\mathscr C_n$. The same argument works for the
corresponding free-scale cases, by choosing such a scale once.

\begin{theorem}[Uniform sharpness]\label{thm:sharp}
For fixed $d,n$ and the data just specified, there are constants
$c,C,c_1>0$ independent of $N$ with the following property.
For any list of $N\ge1$ weights in $\Delta^d$ there is a family
satisfying \eqref{eq:jet}, the prescribed data and horizon conditions,
admissible at every listed weight, such that
\[
 \inf_{\lambda\in\Delta^d,\ y\in M} S_{-\log\rho_\lambda}(y)
 \le -c_1 N^{-2/h},\qquad h=\min(n,d).
\]
The variation can be supported in one fixed spatial ball. The
constants are uniform over all choices of test weights.
\end{theorem}

\begin{proof}
Project the simplex to coordinates $\lambda_1,\ldots,\lambda_h$
and denote the map by $\pi$. Its image contains an $h$-dimensional
closed cube of positive side length in the interior of
$\{v_i\ge0,\ \sum v_i\le1\}$. Choose
$\tau=\gamma N^{-1/h}$ with $\gamma>0$ sufficiently small that the
union of $N$ closed balls of radius $\tau$ has volume strictly smaller
than that cube and $\tau\le1$. There is a point $v$ in the cube
whose distance to every projected test weight exceeds $\tau$.
Set $\xi(\lambda)=\pi\lambda-v$, completed by zeros to a vector
in $\R^n$. It is bounded uniformly in $N$ and $v$.

Use one ball $B_1$ in the background of
Section~\ref{sec:prepare}. On this ball set
\[
 h_0=1+\psi_1\big(\sigma V_{\xi(\lambda)}
                 +\sigma^2\gamma_0\tau^2 V_2\big)
\]
and set $h_0=1$ elsewhere. The density is $\rho_*h_0$.
We will fix $\gamma_0>0$ small, then fix $\sigma>0$ small, both
independent of $\tau$ and $v$. Uniform compactness of the ranges
permits $1/2\le h_0\le3/2$, preservation of the obstacle gap,
and positivity of $\mathcal T_{g_*}(h_0)$ on the whole transition
region for sufficiently small $\sigma$. Outside this ball the
background is admissible. All densities obey \eqref{eq:jet} with
uniform constants by fixed spatial support and bounded coefficients.

At the plateau $\psi_1=1$ use \eqref{eq:mainlocal} with
$\eta=\sigma$ and $l=\gamma_0\tau^2$. Write
$K_2=\sup_{\overline{\mathcal B_0}}\sqrt{\beta}|dV_2|_*$.
At a listed weight $|\xi|\ge\tau$. If
$\sigma\gamma_0 K_2\le\sqrt q/2$, then
\[
 \sqrt{\beta}|dV_\xi+\sigma\gamma_0\tau^2 dV_2|_*
 \ge \sqrt q\,\tau/2.
\]
Thus the bracket in \eqref{eq:mainlocal} is at least
$(q/6-B\gamma_0)\tau^2$. Take $0<\gamma_0<q/(12B)$.
The nonnegative source term preserves the sign.

Choose instead a weight with $\pi\lambda=v$. At the centre of
$B_1$ the source is zero, $\xi=0$ and the bracket is at most
\[
 2\sigma^2\gamma_0^2\tau^4K_2^2-b\gamma_0\tau^2
 \le -\tfrac12 b\gamma_0\tau^2
\]
after one more fixed decrease of $\sigma$. The curvature expression
$\mathcal T_{g_*}(h_0)$ is bounded above there by
$-\sigma^2 b\gamma_0\tau^2/2$. To translate to the desired scalar,
\eqref{eq:transform} gives
\[
 S_{-\log(\rho_*h_0)}
    =\ell^{-2}\rho_*^{2/(n-1)}
                  \mathcal T_{g_*}(h_0)/h_0
\]
when $g_*$ is written at unit scale. The multiplier is uniformly
bounded below by a positive constant. Substituting $\tau$ proves
the asserted negative bound.
\end{proof}

The lower bound applies also to a deterministic strategy receiving
only yes or no answers to admissibility queries. Run the strategy
on the transcript consisting of affirmative answers, which is
realized by the constant family $\rho_\lambda=\rho_*$. For its
first $N$ queries the theorem gives a second family with the same
answers but the indicated negative curvature. Thus a certificate
based solely on these answers cannot guarantee a smaller uniform
error order. This statement places no restriction on methods with
direct access to derivatives or other information about the densities.

The constants in the lower bound concern one fixed set of uniform
bounds \eqref{eq:jet} large enough to contain the constructed
families. We make no claim for a prescribed pair $c,C$ so restrictive
that only trivial families are possible. Within the stated model,
the grid of Proposition~\ref{prop:grid} and the lower bound have
matching exponents when the cost is the number of weights.

\section[Topology of loci]{Topology of the parameter loci}\label{sec:topology}

The classification permits complicated loci in fixed spatial
dimension. We give a finite description for one class and an
offset estimate that recovers its homology. Throughout this section
the prescribed data correspond to $\mathscr C_n$.

\subsection{Forbidden supports}

Let $\mathcal J$ be a collection of nonempty subsets of a set of
$N$ indices. Define
\[
 C(\mathcal J)=
 \left\{\lambda\in\Delta^{N-1}:
             \prod_{i\in J}\lambda_i=0
              \ \text{for each }J\in\mathcal J\right\}.
\]
Thus the support of a good parameter cannot contain any member
of $\mathcal J$. The locus is a union of faces.

\begin{proposition}\label{prop:forbidden}
If every $J\in\mathcal J$ has size at most $n$, then
$C(\mathcal J)$ is an admissible locus. Every nonempty finite
simplicial complex is homeomorphic to such a locus with only
two-element forbidden sets.
\end{proposition}

\begin{proof}
At an excluded point choose a violated $J$. Fixing its at most
$n$ positive coordinate values gives a slice disjoint from the
locus. This proves \eqref{eq:slice}, so the classification applies.

For a finite simplicial complex with at least one vertex, take as
indices all its nonempty faces. Forbid precisely the pairs of faces
incomparable under inclusion. A support is allowed exactly when
it forms a chain. The resulting complex is the barycentric
subdivision of the given complex. To see the homeomorphism, map
the vertex for a face to its barycentre and extend linearly on
chains. In a face with barycentric coordinates
$x_1\ge\cdots\ge x_l>0$ in decreasing order, set $x_{l+1}=0$.
The point is the combination of the barycentres of the first $j$
vertices with weights $j(x_j-x_{j+1})$, $1\le j\le l$.
These weights sum to one and each coordinate is recovered by
telescoping. Ties affect only terms of weight zero. This is the
unique preimage supported on a chain after zero coordinates are
dropped. Compactness and the Hausdorff property give the claimed
homeomorphism. See also \cite{Munkres} for simplicial subdivision.
\end{proof}

In this realization all vertex densities are admissible. For two
vertices every nontrivial mixture of them fails precisely when the
pair is forbidden. Thus all face incidences of the subdivision can
be read from good or bad midpoints, even though the general testing
theorem requires much more than pair information. This is a
consequence of the prescribed form of the locus in the proposition.

\subsection{Recovery from offsets}

We use the $\ell^1$ metric in the simplex. For compact nonempty
$C$ let $C_r$ be its closed $r$-neighbourhood within the simplex.
For the following statement $C$ may be any nonempty union of closed
faces. The point of using two offsets is that a Hausdorff perturbation
of a set may change its topology at scale zero. Compare the general
stability theory for persistent homology \cite{CSEH}. Here the
constants follow from a direct coordinate map.

\begin{lemma}\label{lem:offset}
For $0<r<2/N$, the inclusion $C\hookrightarrow C_r$ is a
homotopy equivalence.
\end{lemma}

\begin{proof}
Define
\[
 T_r(\lambda)_i=
   \frac{(\lambda_i-r/2)_+}
        {\sum_j(\lambda_j-r/2)_+}.
\]
Some coordinate exceeds $r/2$, since $Nr/2<1$. The distance
to a face supported on an index set $S$ is
$2\sum_{i\notin S}\lambda_i$. In fact this mass has to be moved
to coordinates in $S$, and any such redistribution attains the
distance. A point of $C_r$ lies within $r$ of some face of $C$.
For this choice of $S$ every coordinate outside $S$ is at most
$r/2$. Thus $T_r$ takes the point into that face.

The segment from $\lambda$ to $T_r(\lambda)$ stays within $r$
of the same face, by the distance formula. On $C$ the support
only shrinks under $T_r$, so that segment stays in $C$. These
straight homotopies prove the assertion. Their definitions do not
depend on choosing a face continuously.
\end{proof}

\begin{corollary}\label{cor:offset}
Let $D'$ be a nonempty compact subset of the simplex at Hausdorff
distance at most $\delta$ from $C$, with $0<\delta<1/(2N)$.
For every degree and any field of coefficients the image of
\[
 H_*(D'_\delta)\longrightarrow H_*(D'_{3\delta})
\]
under inclusion is isomorphic to $H_*(C)$.
\end{corollary}

\begin{proof}
There is a chain of inclusions
\[
 C\ \subseteq\ D'_\delta\ \subseteq\ C_{2\delta}
 \ \subseteq\ D'_{3\delta}\ \subseteq\ C_{4\delta}.
\]
By the lemma both maps from $C$ to the later offsets of $C$
induce isomorphisms on homology. The map out of $H_*(D'_\delta)$
to $H_*(C_{2\delta})$ is therefore surjective. The map from
$H_*(C_{2\delta})$ to $H_*(D'_{3\delta})$ is injective by the
isomorphism after composing with the last map. This identifies the
middle image.
\end{proof}

The perturbation model here differs from a uniform perturbation of
the densities. In fact Section~\ref{sec:perturb} realizes every
allowed graph with weights arbitrarily close to one common profile
in any fixed finite number of derivatives. In particular even the
empty locus and the full simplex can occur arbitrarily close in
density space. The preceding offset estimate assumes approximation
in parameter space itself.

\subsection{Questions suggested by the classification}

The proof uses two independent features of the Schwarzschild
background. The harmonic factor allows the first and second
derivative tests to be prescribed in a region where the scalar
curvature vanishes. The radial comparison ensures, separately, that
the perimeter of an enclosure cannot decrease there. Proposition~\ref{prop:slice} requires neither feature. It is natural to ask for
an intrinsic condition on a general asymptotically flat exterior
under which that necessary condition on parameter loci is again
sufficient.

A second issue concerns the location of the perturbation at weak
equality. In our construction at fixed scale the perturbations occur
between the two minimizing spheres. Theorem~\ref{thm:exposed}
forces the positive source away from the component containing
infinity, but does not classify all possible arrangements of
minimizing boundaries for nonradial metrics. Such a classification
could specify the permissible localization regions without a prior
choice of radial profile.

Finally, the smallness of the amplitudes needed to handle countably
many prescribed exclusions has no uniform lower bound. The finite
testing theorem quantifies the worst negative value detectable under
a bound on two spatial derivatives. A corresponding classification
with a prescribed lower bound on the amount of curvature violation
away from the good set would require control of the separating
margins over the full family of slices.


\small
\begin{thebibliography}{99}
\markboth{References}{}
\bibitem{AFP}
L.~Ambrosio, N.~Fusco and D.~Pallara.
\emph{Functions of Bounded Variation and Free Discontinuity Problems}.
Oxford Mathematical Monographs, Clarendon Press, 2000.

\bibitem{ADM}
R.~Arnowitt, S.~Deser and C.~W. Misner.
The dynamics of general relativity.
In L.~Witten, ed., \emph{Gravitation: An Introduction to Current
Research}, Wiley, 1962, 227--265. Reprint \arx{gr-qc/0405109}.

\bibitem{ABR}
S.~Axler, P.~Bourdon and W.~Ramey.
\emph{Harmonic Function Theory}. Second edition.
Graduate Texts in Mathematics 137, Springer, 2001.

\bibitem{BO}
J.~Baldauf and T.~Ozuch.
Spinors and mass on weighted manifolds.
\emph{Comm. Math. Phys.} \textbf{394} (2022), 1153--1172.
\arx{2201.04475}.

\bibitem{Bartnik}
R.~Bartnik.
The mass of an asymptotically flat manifold.
\emph{Comm. Pure Appl. Math.} \textbf{39} (1986), 661--693.

\bibitem{Bray}
H.~L. Bray.
Proof of the Riemannian Penrose inequality using the positive mass
theorem. \emph{J. Differential Geom.} \textbf{59} (2001), 177--267.
\arx{math/9911173}.

\bibitem{BC}
H.~L. Bray and P.~T. Chru\'sciel.
The Penrose inequality. In P.~T. Chru\'sciel and H.~Friedrich, eds.,
\emph{The Einstein Equations and the Large Scale Behavior of
Gravitational Fields}, Birkh\"auser, 2004.
\arx{gr-qc/0312047}.

\bibitem{BrayLee}
H.~L. Bray and D.~A. Lee.
On the Riemannian Penrose inequality in dimensions less than eight.
\emph{Duke Math. J.} \textbf{148} (2009), 81--106.
\doiurl{10.1215/00127094-2009-020}.

\bibitem{CZ}
J.~Chu and J.~Zhu.
A non-spin method to the positive weighted mass theorem for weighted
manifolds. \emph{J. Geom. Anal.} \textbf{34} (2024), article 272.
\arx{2305.12909}.

\bibitem{CSEH}
D.~Cohen-Steiner, H.~Edelsbrunner and J.~Harer.
Stability of persistence diagrams.
\emph{Discrete Comput. Geom.} \textbf{37} (2007), 103--120.
\doiurl{10.1007/s00454-006-1276-5}.

\bibitem{Danskin}
J.~M. Danskin.
\emph{The Theory of Max-Min and Its Application to Weapons Allocation
Problems}. Econometrics and Operations Research 5, Springer, 1967.

\bibitem{Evans}
L.~C. Evans.
\emph{Partial Differential Equations}. Second edition.
Graduate Studies in Mathematics 19, American Mathematical Society, 2010.

\bibitem{FS}
A.~Freire and F.~Schwartz.
Mass-capacity inequalities for conformally flat manifolds with
boundary. \emph{Comm. Partial Differential Equations} \textbf{39}
(2014), 98--119. \arx{1107.1407}.

\bibitem{Giusti}
E.~Giusti.
\emph{Minimal Surfaces and Functions of Bounded Variation}.
Monographs in Mathematics 80, Birkh\"auser, 1984.

\bibitem{HI}
G.~Huisken and T.~Ilmanen.
The inverse mean curvature flow and the Riemannian Penrose inequality.
\emph{J. Differential Geom.} \textbf{59} (2001), 353--437.

\bibitem{LLS}
M.~B. Law, I.~M. Lopez and D.~Santiago.
Positive mass and Dirac operators on weighted manifolds and smooth
metric measure spaces. \emph{J. Geom. Phys.} \textbf{209} (2025),
article 105386. \arx{2312.15441}.

\bibitem{LS}
D.~A. Lee and C.~Sormani.
Near-equality of the Penrose inequality for rotationally symmetric
Riemannian manifolds. \arx{1109.2165} (2011).

\bibitem{Lee}
J.~M. Lee.
\emph{Introduction to Smooth Manifolds}. Second edition.
Graduate Texts in Mathematics 218, Springer, 2013.

\bibitem{LP}
J.~M. Lee and T.~H. Parker.
The Yamabe problem. \emph{Bull. Amer. Math. Soc. (N.S.)}
\textbf{17} (1987), 37--91.

\bibitem{Maggi}
F.~Maggi.
\emph{Sets of Finite Perimeter and Geometric Variational Problems:
An Introduction to Geometric Measure Theory}.
Cambridge Studies in Advanced Mathematics 135, Cambridge
University Press, 2012.

\bibitem{Mattila}
P.~Mattila.
\emph{Geometry of Sets and Measures in Euclidean Spaces:
Fractals and Rectifiability}.
Cambridge Studies in Advanced Mathematics 44, Cambridge
University Press, 1995.

\bibitem{McCormick}
S.~McCormick.
Mass, staticity, and a Riemannian Penrose inequality for weighted
manifolds. \emph{SIGMA} \textbf{22} (2026), 041.
\doiurl{10.3842/SIGMA.2026.041}.

\bibitem{Munkres}
J.~R. Munkres. \emph{Elements of Algebraic Topology}.
Addison-Wesley, 1984.

\bibitem{Osipchuk}
T.~M. Osipchuk. On semiconvexity and weak semiconvexity.
\arx{1711.04757} (2017).

\bibitem{Park}
S.~Park. Outward minimizing $p$-capacity, horizons, and
Schwarzschild rigidity. \arx{2609.09813} (2026).

\bibitem{Pinelis}
I.~Pinelis. On the extreme points of moments sets.
\arx{1204.0249} (2012).

\bibitem{Rockafellar}
R.~T. Rockafellar. \emph{Convex Analysis}.
Princeton Mathematical Series 28, Princeton University Press, 1970.

\bibitem{Rudin}
W.~Rudin. \emph{Functional Analysis}. Second edition.
McGraw-Hill, 1991.

\bibitem{Schneider}
R.~Schneider. \emph{Convex Bodies: The Brunn--Minkowski Theory}.
Second expanded edition. Encyclopedia of Mathematics and its
Applications 151, Cambridge University Press, 2014.

\bibitem{Simon}
L.~Simon. \emph{Lectures on Geometric Measure Theory}.
Proceedings of the Centre for Mathematical Analysis 3,
Australian National University, 1983.

\bibitem{Winkler}
G.~Winkler. Extreme points of moment sets.
\emph{Math. Oper. Res.} \textbf{13} (1988), 581--587.
\doiurl{10.1287/moor.13.4.581}.

\bibitem{ZVS}
Y.~Zelinskii, I.~Vyhovska and M.~Stefanchuk.
Generalized convex sets and shadows problem.
\arx{1501.06747} (2015).
\end{thebibliography}
\end{document}